\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.04in,headheight=14pt,headsep=17pt,footskip=29pt]{geometry}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,tikz}
\usepackage[hidelinks,bookmarksnumbered=true,
  pdftitle={QMA-completeness of uniform XXZ chains and dilute repulsive Fermi-Hubbard chains},
  pdfauthor={Peiwei Wu and Qian Peng},
  pdfsubject={Ground energies of open quantum chains with programmable magnetic fields}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}
\newcommand{\step}[1]{\par\medskip\noindent\textbf{#1.}\enspace\ignorespaces}
\newcommand{\yes}{\textsc{yes}}
\newcommand{\no}{\textsc{no}}
\newcommand{\hist}{T_{\mathrm{hist}}}
\newcommand{\ii}{\mathrm{i}}
\DeclareMathOperator{\ran}{ran}
\DeclareMathOperator{\tr}{tr}
\makeatletter
\def\ps@preprint{%
  \def\@oddhead{\small\itshape P. Wu and Q. Peng\hfill
    Uniform XXZ and dilute Fermi--Hubbard chains\hfill\normalfont\small\thepage}%
  \let\@evenhead\@oddhead
  \let\@oddfoot\@empty\let\@evenfoot\@empty}
\makeatother
\title{\LARGE\bfseries QMA-completeness of uniform XXZ chains\\[2pt]
  and dilute repulsive Fermi--Hubbard chains}
\author{Peiwei Wu\qquad Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.}}
\date{December 26, 2026}

\begin{document}
\maketitle
\begin{abstract}
Deciding the total ground energy of an open spin-$1/2$ Fermi--Hubbard chain
with unit hopping and fixed polynomial-time computable repulsion $U>0$ is
QMA-complete for magnetic fields of norm at most $N^{-\nu}$ and promise
gap at least $N^{-\xi}$, for fixed rationals $0\le\nu<3/2$ and $\xi>2\nu$.
Only the fields vary by site, and they can vanish beyond site $\lfloor N^\omega\rfloor$
while the prescribed charge satisfies $2\le m\le\min(N,N^\delta)$, for
any fixed rationals $\omega>2\nu/3$ and $\delta>0$. A trial state extending
a singlet away from contact attains the exchange to the required accuracy.
We compute the correction to the oscillating confinement field from the
distribution of ordered electron positions.

For open qubit chains with identical bonds $XX+YY+sZZ$ and fixed
polynomial-time computable real $s$, we prove QMA-completeness for any
fixed rational field cap above $2(1+s)$ if $s\ge-1$ or $2\sqrt{s^2-1}$
if $s<-1$. For $s\ge-1$ the fields may instead lie within $N^{-2+\eta}$
of $-2(1+s)e_z$ for any fixed rational $0<\eta\le2$.
\end{abstract}

\section{Ground energy on an open chain}\label{sec:main}

How much information can weak magnetic fields encode if every bond of a
chain is fixed? Rescaling the Hamiltonian makes the fields weak, but also
weakens the bonds. We instead move the encoded spins farther apart.

For example, fields of norm at most $1/N$ on the first $\lfloor N^{3/4}\rfloor$
sites suffice for the electron problem at any fixed rational gap exponent
above two. The other sites have zero field and the same hopping. The gap
separates decision thresholds, not consecutive eigenvalues.

The effect of separation is visible in a determinant of two adjacent
orbital rows. Nearly parallel rows make the determinant small. In the
XXZ chain this suppresses an unwanted interaction. For electrons its
square sets the exchange energy. A hop onto an occupied site can lower a
singlet's energy, but at fixed repulsion the kinetic cost can offset the gain.

\subsection{Problems and results}

The input lists a rational three-vector at each of $N$ sites and rational
thresholds $a<b$. With $E(H)=\lambda_{\min}(H)$ the promise is $E\le a$ or
$E\ge b$. The gap $b-a$ is at least inverse polynomial in $N$: some fixed
polynomial suffices for hardness and membership holds for each fixed
polynomial. The field and particle bounds are promises, so a verifier need
not decide equality at a real boundary.

All reductions are deterministic polynomial-time many-one reductions.
Simulation inputs, including tolerances, are binary rationals unless specified
as integers. We count bit operations, including writing the full chain;
the input bit length need not be bounded by the site count. A fixed real
coupling comes with an algorithm giving error at most $2^{-q}$ in time
polynomial in $q$. The reduction is for each fixed model, with no advice
depending on input length. In particular it need not decide from a program
for $s$ which side of $-1$ contains $s$.

We use Euclidean norms on vectors and operator norms on matrices. Write
$\sigma=(X,Y,Z)^{\mathsf T}$ with $Z|0\rangle=|0\rangle$ and $e_z=(0,0,1)^{\mathsf T}$.
In Pauli units the XXZ chain of anisotropy $s$ is
\begin{equation}\label{eq:xxz}
 H_s(h)=\sum_{j=1}^{N-1}(X_j X_{j+1}+Y_j Y_{j+1}+s Z_j Z_{j+1})
                +\sum_{j=1}^N h_j\cdot\sigma_j .
\end{equation}

\begin{theorem}[Uniform XXZ chain]\label{thm:xxz}
For each fixed polynomial-time computable $s\in\mathbb R$, the ground-energy
problem for~\eqref{eq:xxz} is QMA-complete under $\max_j\|h_j\|_2\le C$
for any fixed rational $C>C_s$, where
\[
 C_s=\begin{cases}
  2(1+s) & s\ge-1,\\
  2\sqrt{s^2-1} & s<-1 .
 \end{cases}
\]
For $s\ge-1$ it is also QMA-complete under the restriction
\[
 \max_j\|h_j+2(1+s)e_z\|_2\le N^{-2+\eta}
\]
for every fixed rational $0<\eta\le2$.
\end{theorem}

These values of $C_s$ are sufficient limiting bounds, not claims of
optimality. In particular,
$4d_0+2$ suffices for any integer $d_0\ge4(1+|s|)$.
Uniformity refers to the bonds. The fields can vary from site to site. Conjugation
by $Z$ on alternating sites reverses both transverse exchange signs and preserves
the field radius about any longitudinal background. In particular, changing $s$
to $-s$ and applying this conjugation covers the overall negative of the bond
in~\eqref{eq:xxz}. At $s=0$ the permitted fields are close to $-2e_z$.
Only at $s=-1$ does the displayed background vanish.

For the spin-$1/2$ Fermi--Hubbard chain let
$c_x=(c_{x\uparrow},c_{x\downarrow})^{\mathsf T}$ be the annihilation operators and
$n_{x\alpha}=c_{x\alpha}^{\dagger}c_{x\alpha}$. Write
\[
 \begin{aligned}
 \mathcal H_U(b)={}&
 -\sum_{x=1}^{N-1}\sum_{\alpha\in\{\uparrow,\downarrow\}}
 (c^\dagger_{x\alpha}c_{x+1,\alpha}+c^\dagger_{x+1,\alpha}c_{x\alpha})\\
 &+ U\sum_x n_{x\uparrow}n_{x\downarrow}
 +\sum_x c_x^\dagger (b_x\cdot\sigma)c_x .
 \end{aligned}
\]
The input also specifies an integer $2\le m\le N$. We minimize in the canonical
$m$-electron sector, writing $E_m$ for its ground energy. There is no spin constraint.

\begin{theorem}[Dilute repulsive Fermi--Hubbard chain]\label{thm:hub}
Fix a polynomial-time computable $U>0$ and rationals
$0\le\nu<3/2$ and $\xi>2\nu$. The problem for $E_m(\mathcal H_U)$ is
QMA-complete with
\[
           \max_x\|b_x\|_2\le N^{-\nu},\qquad b-a\ge N^{-\xi}.
\]
Hopping is one and only the magnetic fields vary by site. For any fixed
rationals $\delta>0$ and $\omega>2\nu/3$ the result holds with both
additional promises
\[
                m\le N^\delta,\qquad b_x=0\quad(x>N^\omega).
\]
\end{theorem}

The particle number is specified, not fixed across instances. It grows
along the hard family while $m/N\to0$. There is
no programmable chemical potential. At half filling we obtain a separate
consequence with polynomially growing $U$ in Section~\ref{sec:half}.

\subsection{Relation to earlier work}\label{sec:prior}

Hallgren, Nagaj and Narayanaswami~\cite{HNN} proved hardness for an open chain
with eight states per site. We use their theorem with the history-length correction
of Gharibian, Karaiskos and Rudolph~\cite[Sec.~7.2, footnote~3]{GKR}, detailed in
Section~\ref{sec:source}. The latter authors prove hardness for qubit
chains with XYZ interactions and fields~\cite[Theorem~1]{GKR}.
Their Theorem~2, stated with proof deferred, gives a period-thirteen pattern with nonzero exchange
coefficients $-1$ and fields of norm less than two. At fixed length only
selected $Z$ fields need carry input data there. We require identical
bonds and allow programmable vector fields.

Unit-weight antiferromagnetic Heisenberg interactions also give hardness
when the graph carries the input, even on triangle-free graphs with a
given three-coloring~\cite{Gr} or on induced subgraphs of
the triangular lattice with maximum degree at most three~\cite{GHR}.
By contrast, for a fixed interaction the energy of a uniform path at
zero field depends only on its length. At each length our only local
input is the field.

Gharibian, Karaiskos and Rudolph~\cite[Sec.~1.3]{GKR} ask about period-one
Heisenberg exchange. Peng and Wu~\cite[Theorem~1]{PW} proved both isotropic cases of
Theorem~\ref{thm:xxz}. Their antiferromagnet is $s=1$ and their ferromagnet becomes
$s=-1$ after the alternating conjugation. The field centers and radii agree in
both cases. Their \emph{Uniform XY chain} result gives hardness with polynomially
bounded fields for
\begin{equation}\label{eq:xy}
 K(f)=-\sum_{j=1}^{m-1}(X_jX_{j+1}+Y_jY_{j+1})+\sum_{j=1}^m f_j\cdot\sigma_j.
\end{equation}
At $s=0$, we strengthen this intermediate result by confining
the fields to a ball about $-2e_z$. Transverse fields are allowed. For longitudinal
fields alone the ordered occupation basis turns~\eqref{eq:xy} into free hopping.

We reproduce the reductions of~\cite[Lemmas~3--5]{PW} so that the only external
hardness input is the eight-state construction. We extend the field construction
of~\cite[Lemma~2]{PW}. When $s\ge-1$ the extra density interaction relative to
$s=-1$ is positive and its compression is quadratic in the transmitted amplitude.
When $s<-1$ even a single doubly occupied bond can have negative energy in that
construction. A steeper spatial profile restores a positive bound on every bond.
Approaching the positivity threshold from below gives the field bound for $s<-1$.

For electrons, Schuch and Verstraete~\cite{SV} used a two-dimensional lattice with
magnetic fields and large repulsion. Their superexchange argument applies to our
half-filled consequence once one starts from the spin path of~\cite{PW}.
The intermediate Hubbard reduction of O'Gorman et al.~\cite{OIW} allows
variable hoppings on a general graph and uses large uniform on-site
repulsion at half filling. Neither construction supplies a
unit-hopping path with fixed repulsion.
On a one-dimensional lattice, Basak and Pu~\cite{BP} derived exchange coefficients
for spatially ordered spins from a spinless fermion state at strong coupling.
Related continuum problems concern strongly interacting confined gases~\cite{V}
and the low-density energy of one-dimensional Fermi gases~\cite{ARS}.
In our lattice problem $U$ stays fixed as
the gas becomes dilute. We must resolve the exchange on a finite path to a
prescribed relative accuracy and produce the confinement using magnetic fields alone.
The averaged negative potential from a rapidly oscillating field has a
continuum analogue in Schr\"odinger homogenization~\cite{CGG}. Here both
the finite-path error and its effect on ordered spins enter the reduction.

\subsection{Adjacent determinants and the two energy scales}

In the XXZ chain the separation between logical modes determines both
the desired hopping and the unwanted density interaction. If $\tau$ is the conductance
between centers and $g$ is the squared norm of a truncated mode, the
target transverse coefficient is $\mu=\tau/(2g)$. A determinant of two
adjacent rows bounds their joint occupation probability by $\tau^2/4$
uniformly over the code. The profile makes $g\tau$ small enough to
suppress even the sum of all the density interactions on the scale $\mu$.

For electrons the same kind of determinant produces the interaction we wish to
retain. We fill the lowest $m$ spatial orbitals once each and attach a spin string
to the ordered positions. Hopping into a double occupation measures the singlet component
of two consecutive spins. A bound on the associated current controls the determinant
even near parallel rows. We then extend the double amplitude over a short interval
of relative positions to reduce its kinetic cost.

The wells have width of order $k$ and depth of order $k^{-2}$, while the
exchange is of order $k^{-3}$ times a small overlap factor. An oscillation
of period $\ell$ creates the wells with a field of order $1/(k\ell)$.
At first order in $\ell/k$ the error on ordered spins consists of a scalar
and longitudinal fields. A determinant of a one-particle matrix gives
their coefficients. Cancelling them leaves errors of order
$(\ell/k)^2 k^{-2}$ up to factors polynomial in the spin input parameters.
This lets $\ell$ approach $\sqrt k$ to within such a factor. Extending the
chain by a field-free interval lets us vary its total length independently
of the wells. In that interval the occupied orbitals decay geometrically.
This freedom gives the simultaneous field, support and energy exponents.

We begin with the last spin simulation because its spatial modes also
explain the electron construction. In the direction of the reduction the
simulations run as follows:
\[
 H_8 \xrightarrow{\text{Lemma~\ref{lem:encoding}}} \mathrm{XYZ}
 \xrightarrow{\text{Lemma~\ref{lem:rank}}} \text{rank at most two}
 \xrightarrow{\text{Lemma~\ref{lem:xy}}} \text{uniform XY}
 \xrightarrow{\text{Lemma~\ref{lem:xxz}}} H_s .
\]
Section~\ref{sec:decision} tracks the thresholds through these maps.
The fixed-$U$ argument in Section~\ref{sec:hub} needs only the resulting
$s=1$ chain with field norms at most five. The two problems share a
verification argument.

\step{Comparing ground energies}
We use the projection lemma of Kempe, Kitaev and Regev~\cite{KKR} with the
residual term of~\cite[Lemma~2.1]{GKR}. We bound the off-diagonal coupling
by the norm of the perturbation on the trial space.

\begin{lemma}\label{lem:comparison}
In the decomposition into the range of an isometry $J$ and its orthogonal
complement, write $H=\left(\begin{smallmatrix}A&B^*\\B&C\end{smallmatrix}\right)$.
If $H$ is Hermitian and $C\ge (E(A)+d)I$ with $d>0$, then
\begin{equation}\label{eq:block}
 E(A)-\|B\|^2/d\ \le\ E(H)\ \le\ E(A).
\end{equation}
If $P=JJ^*$, $S\ge g(I-P)$, $g>0$, $V=V^*$ and $\Delta g>2\|V\|$, then
\begin{equation}\label{eq:projection}
 -\frac{\|VJ\|^2}{\Delta g-2\|V\|}
 \le E(\Delta S+V)-E(J^*VJ)
 \le \Delta\|J^*SJ\|.
\end{equation}
\end{lemma}

\begin{proof}
For a unit vector whose complementary component has norm $x$, the energy is at least
$E(A)+dx^2-2\|B\|x$. Minimization and restriction to the first block
give~\eqref{eq:block}. For the lower bound in~\eqref{eq:projection}, replace $S$
by $g(I-P)$ before applying~\eqref{eq:block} with $d=\Delta g-2\|V\|$.
The off-diagonal norm is then at most $\|VJ\|$, without any invariance
assumption on the original penalty. For the upper bound the image under
$J$ of a minimizing vector of $J^*VJ$ is an admissible trial state.
\end{proof}

\section{Uniform XXZ exchange at fixed anisotropy}\label{sec:xxz}

For $s=-1$ the construction below is the ferromagnetic comparison of
\cite[Sec.~2]{PW} in an alternating basis. For $s\ge-1$ the same profiles work
once the longitudinal background and endpoints are adjusted. We will see directly
why this choice fails for stronger attraction.

\begin{lemma}[{The XXZ simulation}]\label{lem:xxz}
Given the chain~\eqref{eq:xy} with $m\ge2$, rational $0<\varepsilon\le1$ and integer $B$ bounding
the absolute values of the field components, enlarge $B$ if necessary so that $B\ge d_0$ for the
fixed integer $d_0\ge4(1+|s|)$. For $s\ge-1$ take any integer $k\ge2$, and for $s<-1$ take $k=2$.
We construct~\eqref{eq:xxz}, a rational scalar $c$ and rational $\mu>0$ with
\begin{equation}\label{eq:simulate}
 |E(H_s)+c-\mu E(K)|\le\varepsilon\mu.
\end{equation}
The fields have norm at most $4d_0+2$. For $s\ge-1$ they are within $5/k^2$ of $b_s=-2(1+s)e_z$.
The length is $O(mk\log((m+1)Bk/\varepsilon))$. The output fields are rational. The length,
$\mu^{-1}$, $|c|$ and the running time are polynomially bounded in input length,
$B,k,\varepsilon^{-1}$ for each fixed $s$.
\end{lemma}

\subsection{Positive edge operators and the field background}\label{sec:positive}

On each side of a center the mode decays toward the next midpoint.
The two arms facing the ends of the chain are twice as long: a second
copy of the decay profile squares the endpoint amplitude. We choose
\[
 A=\left\lceil\log_2(2^{20}(m+1)Bk/\varepsilon)\right\rceil,\quad
 T=256A,\quad L=k(T+2),\quad N=2L(m+1)+1.
\]
The sites are $0,\ldots,N-1$, with centers $c_j=2Lj$, $1\le j\le m$. Between consecutive centers
both arms point toward their common midpoint. Each outermost arm runs from a center to the end of the
chain, a distance $2L$. For $s\ge-1$, on a length-$L$ arm assign to edge $i$ in the outward
direction
\[
 r_i=1-\frac{\min(i,L+1-i,k)}{k^2},\qquad
 w_0=1,\quad w_i=\prod_{a=1}^i r_a,\quad p=w_L.
\]
These ratios lie in $[1/2,1)$ and consecutive ratios differ by at most $1/k^2$. For $s<-1$ instead
set every $r_i=1/d_0$ and define $w_i,p$ by the same products. This steeper decay protects
configurations with a pair of neighboring particles even at strong attraction. In both cases on an
outer arm repeat the full list twice, with $w_{L+i}=p w_i$.

With $n=(I-Z)/2$ and $M_{uv}=|10\rangle\langle01|+|01\rangle\langle10|$ on neighboring spins,
the operators associated with a directed edge $u\to v$ of ratio $r$ are
\[
 F_{uv}=2(rn_u+r^{-1}n_v-M_{uv}),\qquad D_{uv}=F_{uv}+4s n_un_v.
\]
Write $F=\sum F_{uv}$ and $D=\sum D_{uv}$. In the single-particle sector the form of $F_{uv}$ is
$2|x_v-rx_u|^2/r$. On $00$ both operators vanish. On $11$ their eigenvalues are $2(r+r^{-1})$ and
$2(r+r^{-1})+4s$. Hence
\begin{equation}\label{eq:comparison}
 F\ge0,\qquad D\ge (2k^4)^{-1}F,
\end{equation}
since for $s\ge-1$ the ratio on $11$ is at least $(1-r)^2/(1+r^2)\ge1/(2k^4)$, and for $s<-1$ it is
$1-2|s|/(d_0+1/d_0)\ge1/2$.

The extra term $D_{uv}(s)-D_{uv}(-1)=4(s+1)n_un_v$ is positive for $s\ge-1$.
For $s<-1$, the eigenvalue on $11$ tends to $4(1+s)<0$ as $r\to1$.
The steep profile avoids this loss of positivity. The edge inequalities sum
without a disjointness assumption and hence control occupied clusters of every length.

No endpoint correction is needed in the steep case: $R_{\rm end}=0$ if $s<-1$.
For $s\ge-1$ the missing edge at each end leads us to add
\[
 R_{\rm end}=2(1+s)(n_0+n_{N-1})\ge0 .
\]
The doubled outer arms suppress leakage from these endpoint corrections. The two-spin part of
$D_{uv}$ is $-XX-YY+sZZ$. Its fields along $Z$ at the tail and head are $-s-r$ and $-s-r^{-1}$,
respectively, and its scalar is $s+r+r^{-1}$. Conjugate at the end by $Z$ on the odd sites to get
$XX+YY+sZZ$, transforming all fields accordingly.

For $s<-1$ every unprogrammed field has norm at most $2(|s|+d_0)$. Now suppose $s\ge-1$. Before the
programming fields below, every field is within $3/k^2$ of $b_s$. Indeed, at a center the deviation
is $2/k^2$, and at a midpoint it is $2/(k^2-1)$. At an ordinary point put $d_i=1-r_i$. The absolute
deviation is
$|d_i-d_{i+1}+d_i^2/(1-d_i)|\le3/k^2$, also at a repeat of the list. At each outer end the
deviation is $1/(k^2-1)$ after the endpoint correction.

\subsection{Exact single-particle extension}\label{sec:extension}

The interaction between centers can be computed without diagonalizing
the chain. Let $h$ be the one-particle matrix of $F$, so $h_{i,i+1}=-2$.
For amplitudes $x\in\mathbb C^m$ on the centers, the form of $h$ has
a minimizing extension $Wx$ at those boundary values. On a
length-$L$ arm write the amplitude as $w_i y_i$. The energy becomes
\[
 \sum_{i=1}^L 2w_{i-1}w_i |y_i-y_{i-1}|^2.
\]
The cumulative resistance is $R_i=\sum_{a=1}^i(2w_{a-1}w_a)^{-1}$, with
$R_0=0$, and the conductance between centers is $\tau=1/(2R_L)$. Between centers with data
$x_j,x_{j+1}$, the solution on the arm from $j$ is
\begin{equation}\label{eq:extension}
 w_i\left(x_j+\frac{R_i}{2R_L}(x_{j+1}-x_j)\right).
\end{equation}
The opposite arm uses the exchanged data. Both have the same midpoint value. On the two outer arms
the solution is just $w_i x_j$. To verify minimization, the increments of $y$ on the whole segment
are proportional to the reciprocal conductances by equality in Cauchy--Schwarz. Thus the minimum on
that segment is $\tau|x_{j+1}-x_j|^2$. There is a unique extension since a zero-energy difference
vanishing at every center vanishes everywhere. If $C$ inserts amplitudes on the centers and zero
elsewhere and $\mathcal L$ is the unweighted path Laplacian on $m$ vertices, then
\begin{equation}\label{eq:response}
 C^* W=I,\qquad W^*hW=\tau\mathcal L,\qquad hW=C\tau\mathcal L .
\end{equation}
The last identity uses stationarity off the centers and the first two identities. We use
$\|\mathcal L\|\le4$.

Let $G=W^*W\ge I$, $U=WG^{-1/2}$, and $q=I-UU^*$. There is an operator inequality
\begin{equation}\label{eq:coercive}
                            h\ge q/(2L^2).
\end{equation}
Indeed, for a physical vector $v$ subtract the extension $WC^*v$ to get $z$ vanishing on the
centers. Its energy is at most that of $v$ by~\eqref{eq:response}. Along each arm, $z_i$ is a sum
of the differences $z_a-r_a z_{a-1}$ with multipliers at most one in absolute value.
Cauchy--Schwarz and the length bound $2L$ give $\|z\|^2\le (2L)^2\langle z,hz\rangle/2$ after
summing the arms. Counting a common midpoint twice only increases the upper estimate. Now
$\|qv\|\le\|z\|$.

For comparison define $W_0$ by putting $w_i$ at distances $0\le i<L$ on both sides of each center
in its own column and zero elsewhere. These columns have disjoint ordered supports. Define
\[
 g=1+2\sum_{i=1}^{L-1}w_i^2,\qquad U_0=W_0/\sqrt g,\qquad
 \mu=\tau/(2g).
\]
Since $R_i\le i/(2w_i^2)$ and $R_L\ge1/(2d_0p^2)$, each entry of $W-W_0$ has absolute value at most
$d_0 Lp$ by~\eqref{eq:extension}, including the tails. Both matrices have entries bounded by one.
Consequently
\begin{equation}\label{eq:gram}
 \begin{aligned}
 \|W-W_0\|&\le BN^2p,& \|G-gI\|&\le2BN^3p,\\
 \|G^{-1/2}-g^{-1/2}I\|&\le2BN^3p,& \|U-U_0\|&\le3BN^4p .
 \end{aligned}
\end{equation}
The inverse square root estimate follows from the scalar mean-value bound on $[1,\infty)$ in an eigenbasis of
$G$.

The numerical scales satisfy
\begin{equation}\label{eq:scales}
 \begin{aligned}
 d_0^{-2(T+2)}&\le p\le 2^{-T},&
    p^2/L&\le\tau\le Bp^2,\\
 p^2/(4L^2)&\le\mu\le Bp^2,&
    p&\le\frac{\varepsilon}{2^{20}(NB)^{20}} .
 \end{aligned}
\end{equation}
For $s<-1$ the product is exactly the lower bound. For $s\ge-1$, $(1-1/k)^k\ge1/4$ by monotonicity
for $k\ge2$ (differentiate its logarithm), and at least $kT$ ratios equal $1-1/k$. The bounds on
$\tau$ follow from those on $R_L$ and $1\le g\le 2L$. Finally $NB\le(2T+5)2^A\le 2^{2A}$ since
$512A+5\le2^A$ for integers $A\ge20$. Also $2^{20}/\varepsilon\le 2^A$. This proves the last
inequality without an asymptotic cutoff.

\subsection{Adjacent occupations in all particle sectors}\label{sec:det}

The transverse fields will mix magnetization sectors. To control the
density interaction on their direct sum, we identify a bit string of
weight $a$ with the exterior product of the $a$ occupied site vectors in
increasing order. For a one-particle isometry $U$ let $\Gamma(U)=\bigoplus_a\bigwedge^a U$. For a
one-particle operator $h$, let $d\Gamma(h)$ act by the sum of $h$ on each of the factors, with
value zero on the vacuum. We have $F=d\Gamma(h)$ because hopping to an empty adjacent site crosses
no occupied site. This also proves the corresponding identity for adjacent hopping on the logical
chain. Positivity is preserved by $d\Gamma$ since it is the restriction of a sum of positive
operators on each tensor power when its input is positive.

The code isometry is $J=\Gamma(U)$ from the $m$ logical spins, with projection $P=JJ^*$. The number operator
$d\Gamma(q)$ counts particles outside $\ran  U$ and dominates $I-P$. Thus~\eqref{eq:comparison}
and~\eqref{eq:coercive} imply
\begin{equation}\label{eq:complement}
 D+R_{\rm end}\ge \gamma(I-P),\qquad \gamma=1/(4k^4 L^2).
\end{equation}
This is a lower bound off the code for the interacting Hamiltonian. It does not require a fixed
total magnetization.

The free part satisfies
\begin{equation}\label{eq:free}
 J^*FJ=d\Gamma(G^{-1/2}\tau\mathcal L G^{-1/2}),\qquad
 \|FJ\|\le4m\tau .
\end{equation}
Indeed~\eqref{eq:response} gives $\|hU\|\le4\tau$. In the antisymmetric tensor realization every
summand in $FJ$ uses $hU$ once and isometries on the other factors, with at most $m$ summands.
Compressing uses $U^*hU$. By~\eqref{eq:gram} the error in replacing the compressed operator by
$(\tau/g)d\Gamma(\mathcal L)$ is at most $16BN^4\tau p$.

For a physical bond $i,i+1$ we claim
\begin{equation}\label{eq:pair}
 \|n_i n_{i+1} J\|\le\tau/2,\qquad
 \|J^*n_i n_{i+1}J\|\le\tau^2/4 .
\end{equation}
Write $W_i$ for row $i$. On an outer arm two successive rows are proportional. Between centers
$j,j+1$ only their two columns occur. The alternating product $W_i\wedge W_{i+1}$ is constant along
this entire segment, including the midpoint. Indeed, $2W_{i+1}=h_{ii}W_i-2W_{i-1}$ off the centers.
At the first edge the determinant in columns $j,j+1$ is $\tau/2$ by the off-diagonal entry
of~\eqref{eq:response}. Right multiplication by $G^{-1/2}$ contracts the norm of an exterior
product.

Annihilation in a one-particle direction $v$ is interior multiplication on exterior products,
denoted $a(v)$. Its norm is at most $\|v\|$ by using a basis starting in that direction. The
product of two annihilations has norm at most the area of their parallelogram, since the component
in the first direction can be subtracted from the second and $a(v)^2=0$. On $J$ the two site
annihilations act by the two rows of $U$ on the logical space, followed by $J$, by the formula for
contraction of a wedge. Their product has norm on each vector equal to the norm of projection onto
simultaneous occupation. This gives the first bound and squaring gives the second. In
particular~\eqref{eq:pair} bounds arbitrary superpositions, with no factor exponential in $m$. At a
physical endpoint the row of $W$ has norm $p^2$, so the same one-row argument gives
\begin{equation}\label{eq:ends}
 \|R_{\rm end}J\|\le4Bp^2,\qquad \|J^*R_{\rm end}J\|\le4Bp^4.
\end{equation}

\subsection{Programming the fields at the centers}\label{sec:program}

The restricted hopping already has the desired strength, but the path
Laplacian also contributes a diagonal term. Write $d_j$ for the degree of logical vertex $j$.
The free compression at the accuracy
of~\eqref{eq:free} is
\[
 \frac{\tau}{g}d\Gamma(\mathcal L)
   =\mu\left[-\sum_{j=1}^{m-1}(X_jX_{j+1}+Y_jY_{j+1})+2\sum_j d_j n_j\right].
\]
To cancel that term and impose the logical fields, we add the following
operator at the centers before the alternating conjugation:
\begin{equation}\label{eq:program}
 \begin{gathered}
 V=\mu\sum_j\left[
   \sqrt g(f_j^x X_{c_j}+f_j^yY_{c_j})+f_j^z I
       -2g(f_j^z+d_j)n_{c_j}\right],\\
 \|V\|\le10NB\tau .
 \end{gathered}
\end{equation}
Spin flips are easiest to compress under $J_0=\Gamma(U_0)$. Each column of $U_0$ occupies its own consecutive
interval, and the intervals are ordered. Thus $J_0$ is the spin tensor product of the maps taking
$|0\rangle$ to the interval vacuum and $|1\rangle$ to that column's one-particle state, with vacant
unused sites. Every term in the expansion is already in increasing order. In particular
$X_{c_j},Y_{c_j},n_{c_j}$ compress to $X_j/\sqrt g,Y_j/\sqrt g,n_j/g$. A spin flip here acts
directly on the bit string. Replacing it by a fermion annihilator would introduce the parity of all
earlier occupations. Telescoping tensor powers of the two isometries in~\eqref{eq:gram} gives
$\|J-J_0\|\le3BN^5p$, so the cost of using $J_0$ for~\eqref{eq:program} is at most $60N^6 B^2\tau
p$. Its compression exactly cancels the degree term and supplies the logical fields.

For $H'=D+R_{\rm end}+V$ we need both a compression bound and an action
bound. Equations~\eqref{eq:scales}, \eqref{eq:free}--\eqref{eq:program} give
\begin{equation}\label{eq:action}
 \|J^*H'J-\mu K\|\le100N^6 B^2\tau p,\qquad \|H'J\|\le32NB\tau .
\end{equation}
For the first bound the density interaction contributes at most $BN\tau^2$ and the ends at most
$4Bp^4\le4BL\tau p^2$. For the second they contribute at most $2BN\tau$ and $4BL\tau$. On $P^\perp$
the lower bound is $\gamma-10NB\tau$ by~\eqref{eq:complement}. Since $42NB\tau\le\gamma/2$
by~\eqref{eq:scales} and $\gamma\ge1/(4N^6)$, inequality~\eqref{eq:block} gives
\begin{equation}\label{eq:relative}
 \frac{|E(H')-\mu E(K)|}{\mu}
 \le 400N^7 B^2p + 32768 N^9 B^2\tau
 <\varepsilon/2 .
\end{equation}
Here $\tau/\mu=2g\le4N$. The last strict inequality follows directly from $\tau\le Bp^2$
and~\eqref{eq:scales}.

After expansion of $n=(I-Z)/2$ and the alternating conjugation, $H'$ becomes
$H_s(h)+cI$. Writing $r_{uv}$ for the assigned edge ratio gives the ideal shift
\[
 c=\sum_{u\to v}(s+r_{uv}+r_{uv}^{-1})+2\max(1+s,0)
      +\mu\sum_j[f_j^z-g(f_j^z+d_j)].
\]
For nonrational $s$ this ideal scalar and the longitudinal fields may need approximation. We round
the scalar and fields, including the transverse square-root factors, to rational values with total
absolute error at most $\varepsilon\mu/4$. The fixed bond itself is unchanged. Before rounding the
added field has norm at most $10NB\tau$ per center. Both this and the rounding allowance are at
most $1/k^2$ by~\eqref{eq:scales}. The preceding field estimates and~\eqref{eq:relative} prove the
claim. Rational products and sums have polynomial bit length, and the other approximations require
only polynomial precision. The lower bound in~\eqref{eq:scales}, with $T=256A$, shows that the
scale is inverse polynomial in the stated parameters. This proves
Lemma~\ref{lem:xxz}.\hfill$\square$

\subsection{Field radius in terms of the physical length}\label{sec:radius}

The coarse bound $4d_0+2$ needs only $k=2$. For the shrinking radius when $s\ge-1$
we must account for the growth of the path as the profile widens. Let
$d=\lceil8/\eta\rceil$ and choose $U_*$ to be the least power of two at least
\[
 \max\{2^{20}(m+1)B/\varepsilon,\ 2^{12}(d+2)\},\qquad k=U_*^d .
\]
Then $A\le(d+1)\log_2 U_*$, and
$N\le k(2T+5)(m+1)\le k U_*^3$, using $\log_2 U_*\le U_*$. Therefore
\[
 N^{2-\eta}/k^2\le U_*^{6-d\eta}\le U_*^{-2}\le1/5.
\]
All parameters stay polynomial for fixed $\eta$. Thus $5/k^2\le N^{-2+\eta}$ at every input length.
For the separate constant cap, a fixed $k\ge2$ with $5/k^2<C-2(1+s)$
suffices, including at $s=-1$.

\step{The constant bound for strong attraction}
Suppose $s=-a<-1$. A constant ratio $0<r<1$ has positive energy on $11$
precisely for $r<r_*=a-\sqrt{a^2-1}$. The longitudinal fields at a center,
midpoint, ordinary site and outer end are respectively
\[
 2(a-r),\qquad 2(a-r^{-1}),\qquad
 2a-r-r^{-1},\qquad a-r^{-1}.
\]
As $r\uparrow r_*$ their largest absolute value tends to
$2\sqrt{a^2-1}$. At equality the field on each arm reduces to the
two kink boundary fields, up to orientation (cf.~\cite{KN}). Indeed,
the tail and head coefficients $a-r_*$ and $a-r_*^{-1}$ are
$\pm\sqrt{a^2-1}$ in Pauli units and cancel in the interior. Our comparison with
$F$ requires strict positivity on $11$. For a fixed rational $C$ above
this limit choose a rational
$r$ in $(1/d_0,r_*)$ leaving a positive rational margin $\zeta$ below $C$
in all four bounds. Strict inequalities can be certified by approximating
the fixed $s$ and searching rational choices in parallel. This is a constant
precomputation.

The interval is nonempty since $1/d_0<1/(2a)<r_*$. Lemma~\ref{lem:xxz}
itself fixes $k=2$ for $s<-1$. We repeat its proof with the new constant
ratio on every edge and a fixed integer $k\ge2$ large enough that
\[
 r^k\le\tfrac12,\qquad
 1-\frac{2a}{r+r^{-1}}\ge\frac1{2k^4},\qquad 2/k^2\le\zeta .
\]
Then~\eqref{eq:comparison} holds unchanged and
$d_0^{-k(T+2)}\le p\le2^{-T}$. Only the lower bound on $p$ in
\eqref{eq:scales} changes, and its reciprocal stays polynomial since $k$
is fixed. The Gram and conductance estimates use $r\ge1/d_0$.
Programming and rounding together cost at most $2/k^2$ in the field
bound. Thus the same error and threshold analysis applies. The limit here
is for this family of profiles, with no optimality assertion for XXZ.

\section{Different incident planes in a uniform XY chain}\label{sec:planes}

The two bonds incident to a spin may require $X,Y$ on one side and $Y,Z$
on the other. Neither bond uses three directions, yet no rotation of a
single spin makes both bonds planar in the same coordinates. A two-spin
ground space supplies the third direction. An additional spin on each
bond then makes the transverse exchange uniform. Here and in the next
two sections we follow the constructions and error bounds of~\cite{PW}.

An XYZ bond is $xXX+yYY+zZZ$. Its rank is the number of nonzero coordinates.

\subsection{A simultaneous perturbation estimate}\label{sec:perturb}

Adjacent replacements share a terminal. Although different auxiliary
blocks decouple at second order, they can contribute a one-site term
at fourth order. We therefore expand the whole Hamiltonian at once.

Suppose $D\ge Q=I-P$, with $P\ne0$ the kernel projection of $D$. Let
\[
 H(t)=D+tV+t^2 W+t^4 C,\qquad PVP=0,
\]
where the coefficients are Hermitian. Set $B\ge\max(1,\|V\|,\|W\|,\|C\|)$, $R=(QDQ)^{-1}$ on $Q$,
$T=RQVP$, $M=QWP$, $A=QVQ$. The Schur complement at zero on $P$ has coefficients
\begin{equation}\label{eq:schur}
 \begin{aligned}
 S_2&=PWP-PVQT,\\
 S_3&=T^*AT-T^*M-M^*T,\\
 S_4&=PCP+T^*QWQT-(M-AT)^*R(M-AT).
 \end{aligned}
\end{equation}
For $d=2$, or $d=4$ with $S_2=S_3=0$, one has
\begin{equation}\label{eq:expansion}
 |E(t^{-d}H(t))-E(S_d)|\le8(8B)^{d+1}t
 \quad(0<t\le1/(16B)).
\end{equation}

Indeed, write $G=QH(t)Q$, $F=QH(t)P$ and $S=PH(t)P-PH(t)QG^{-1}F$.
Expanding $G^{-1}$ through order two gives $R,-RAR,RARAR-RQWQR$,
hence~\eqref{eq:schur}. The block $PH(t)Q$ is holomorphic in $t$;
taking the adjoint of the opposite block at complex arguments would
lose this property. On the disk $|t|\le1/(8B)$ the perturbation norm is at most $1/4$, so $\|G^{-1}\|\le2$
and $\|S\|\le1$. Cauchy's estimate gives $\|S-t^d S_d\|\le2(8Bt)^{d+1}$ and
$\|S\|\le2(8Bt)^d\le1/2$ at the real $t$ in~\eqref{eq:expansion}. For real $t$ there is an exact
congruence
\[
 H(t)=U^*(S\oplus G)U,\qquad
 U=\begin{pmatrix}I&0\\G^{-1}F&I\end{pmatrix},\qquad
 \|U^{\pm1}\|\le1+4Bt.
\]
Since $G\ge3I/4$, the least eigenvalue of $S\oplus G$ is $E(S)$. The Rayleigh quotient after
changing variables lies at its minimum between $E(S)(1+4Bt)^{\pm2}$ in whichever order they occur.
This follows by using the two norm bounds for the denominator and testing a minimizing vector of
$S\oplus G$. Thus $|E(H(t))-E(S)|\le12Bt\|S\|$. Together the errors are at most
$2(8Bt)^{d+1}+24Bt(8Bt)^d=5(8Bt)^{d+1}$ before division by $t^d$,
which proves~\eqref{eq:expansion}.

For an error allowance $\xi\in(0,1]$, let the integer $B$ bound one plus the sum of
absolute Pauli coefficients in $V,W,C$. We choose the largest power of two satisfying
\begin{equation}\label{eq:dyadic}
 t\le\min\{1/(16B),\ \xi/[8(8B)^{d+1}]\}.
\end{equation}
In particular $t^{-1}$ is an integer. With disjoint penalized blocks in unique ground states, a
centered $V$ exciting only one block per summand has zero second-order cross terms between
different blocks. This follows from the decomposition by excited blocks, which $R$ preserves,
including when old sites are shared.

\subsection{A two-spin ground space}\label{sec:doublet}

Suppose the left edge uses $X,Y$ and the right edge uses $Y,Z$. One physical spin with XY couplings
has only two available incident directions. We need boundary observables whose restrictions supply
three orthogonal directions, with one shared by both sides.

The parameter $r>1$ is determined by $r^2+r^{-2}=1+\sqrt5$.
This choice will make the two unshared directions orthogonal. Let
\[
 a=\frac{2\sqrt2\,r}{1+r^2},\quad b=\frac{1-r^2}{1+r^2},\qquad
 D_*=2I-XX-YY+a(X_1-X_2)+b(Z_1+Z_2).
\]
In the order $00,01,10,11$ form the matrix
\[
 W=\begin{pmatrix}0&-r^2\\1&-\sqrt2 r\\1&0\\0&1\end{pmatrix}.
\]
Direct multiplication gives $D_*W=0$. The two remaining eigenvalues of the penalty are $4(1\pm r/(1+r^2))$, as follows
from the trace and the trace of the square after removing the two zero roots. The gap is at least
two. Write $G=W^*W$, $U=WG^{-1/2}$, and $[O]=U^*OU-\tfrac12\tr (U^*OU)I$. On the traceless
Hermitian matrices use $\langle S,T\rangle=\tr (ST)/2$. Put $D_r=r^4+r^2+1$. The Gram matrix for
$[X_1],[X_2],[Y_1],[Y_2]$ is
\begin{equation}\label{eq:axes}
 \begin{pmatrix}
 u&v&0&0\\v&u&0&0\\0&0&w&w\\0&0&w&w
 \end{pmatrix},\qquad
 \begin{aligned}
 u&=\frac{(r^4+1)^2}{2D_r^2},\qquad
 w=\frac{(1+r^2)^2}{2D_r},\\
 v&=\frac{r^8-2r^6-2r^4-2r^2+1}{2D_r^2}.
 \end{aligned}
\end{equation}
For example, use
$G=\left(\begin{smallmatrix}2&-\sqrt2r\\-\sqrt2r&(1+r^2)^2\end{smallmatrix}\right)$ and
$B_O=G^{-1}W^*OW$. Each entry is $\tr (B_OB_{O'})/2-\tr (B_O)\tr (B_{O'})/4$ by similarity. The
numerator of $v$ divided by $r^4$ equals $z^2-2z-4$ for $z=r^2+r^{-2}$. Hence $v=0$, $u,w>0$ and
$[Y_1]=[Y_2]$.

To fix the orientation, orthonormalize the columns of $W$ in their displayed order. In the
resulting basis the centered restrictions of $X_1,X_2,Y_1,Y_2$ are $a_rX+b_rZ,a_rX-b_rZ,c_rY,c_rY$,
respectively, where
\[
 a_r=\frac{1-r^2}{\sqrt{2D_r}},\qquad
 b_r=\frac{r(1+r^2)}{\sqrt2\,D_r},\qquad
 c_r=\frac{1+r^2}{\sqrt{2D_r}}.
\]
Indeed the two basis vectors are $(0,1,1,0)^{\mathsf T}/\sqrt2$ and
$(-r^2,-r/\sqrt2,r/\sqrt2,1)^{\mathsf T}/\sqrt{D_r}$. Since $v=a_r^2-b_r^2=0$
and $a_r<0<b_r$, the signed product is
\[
 \frac{[X_1]}{\sqrt u}\frac{[Y_1]}{\sqrt w}
       =\ii\,\frac{[X_2]}{\sqrt u}.
\]
A change to the basis given by $U$ preserves this identity. Subtracting the compressed
mean from each physical operator and dividing by its length gives the required frame. The left
representatives of $X,Y$ use $X_1,Y_1$ and the right representatives of $Y,Z$ use
$Y_2,X_2$. For any other labeling, correct an odd permutation with one sign change
absorbed in the coefficients. A right-handed Pauli frame is unitarily equivalent
to the standard one by diagonalizing one direction and fixing the phase of another.

\subsection{Uniform XY exchange from rank-two bonds}\label{sec:planar}

The doublet resolves the conflict of planes. The two strengths on each
planar bond can still differ, so we next encode their ratio in the
polarization of a single intervening spin.

\begin{lemma}[{Peng and Wu~\cite[Lemma~3]{PW}}]\label{lem:xy}
For a rational XYZ path $H$ on $n\ge2$ spins with fields and possible scalar, whose bonds have rank
at most two, and rational $0<\varepsilon\le1$, one can construct~\eqref{eq:xy} on $m\le4n-1$ spins,
a positive integer $\ell$ and rational $c_0$ such that
\begin{equation}\label{eq:xyerror}
                 |E(H)-\ell E(K)-c_0|\le\varepsilon.
\end{equation}
All strengths, $\ell$, $|c_0|$ and the running time are polynomially bounded in the input length,
an upper bound on the input magnitudes and $\varepsilon^{-1}$.
\end{lemma}

Each edge lies in a coordinate plane; for rank one or zero we complete the
plane arbitrarily. A vertex with just one incident plane, including an
endpoint, needs only a single spin. A signed coordinate permutation of
determinant one identifies the plane with physical $X,Y$. If the two
planes differ, we use the block of Section~\ref{sec:doublet} with their
common axis assigned to the shared direction. Every logical field is available using one-site terms
and a scalar. Every edge is available by multiplying the centered representatives on the facing
endpoints of its two blocks. Upon expansion this gives fields, scalars and a real $2\times2$
interaction on physical $X,Y$ with at most one nonzero entry per row and column. This last property
holds because each logical edge pairs distinct axes with themselves. The penalty inside a doubled
vertex also has this property.

Let $V$ be the sum of representatives and let $M\ge1$ bound its total absolute coefficient sum.
For $\xi=\varepsilon/8$ we add the penalty $\Delta\sum D_*$ on doubled vertices, if any, with
$\Delta=\lceil2M+M^2/\xi\rceil+1$. The tensor product of the codes compresses $V$ exactly to $H$,
so~\eqref{eq:projection} with $g=1$ gives error at most $\xi$.

Because the path is open, local signed permutations of $X,Y$ can make
every planar edge diagonal with nonpositive entries. Once the left frame
is fixed, permuting the two right axes aligns the nonzero entries and
their signs can be made negative. There is no closing bond to constrain
the last frame. Choosing the sign of $Z$ equal to the planar determinant
extends each permutation to a proper rotation, which acts on the fields as well.

An arbitrarily small bond would require a large penalty on the intervening
spin. On the path of $p$ current spins we round each nonnegative bond
magnitude down to a multiple of a dyadic step
$\lambda\in(\xi/(8p),\xi/(4p)]$. Only a bond with both entries zero is replaced by
$-\lambda XX$; one direction may still vanish. The combined cost is
$\le3p\lambda<\xi$. Each bond is now $-m_e$ times a planar diagonal matrix with entries $1,\rho_e$
in either order, $m_e\ge\lambda$ and $0\le\rho_e\le1$.

We now insert one spin on each edge. Let $q\ge1$ be the least integer with $2q^2\ge\max_e m_e$ and put
$d_e=2q^2/m_e$. Write $x_e$ for the planar unit vector along the smaller entry and set
$u_e=\sqrt{1-\rho_e}\,x_e+\sqrt{\rho_e}\,e_z$. In a tie either axis gives
$u_e=e_z$. The penalty and coupling are
\[
 D=\sum_e d_e(I-u_e\cdot\sigma_e)/2,\qquad
 V_e=-q\sum_{a\in\{X,Y\}}(\sigma_l^a+\sigma_r^a)(\sigma_e^a-u_e^a I)
\]
for edge $e=(l,r)$, with $V=\sum V_e$. In the ancillary ground state the real centered covariance
on $X,Y$ is $I_2-u_{e,\parallel}u_{e,\parallel}^{\mathsf T}$, by the Pauli product rule. Thus the
cross term in $S_2$ is
\[
       -\frac{2q^2}{d_e}(I_2-u_{e,\parallel}u_{e,\parallel}^{\mathsf T}),
\]
exactly the required bond. For each end separately, with $V_{e,l}$ its summand, the self term is
$-\langle V_{e,l}^2\rangle_e/d_e$ where the expectation is over the ancillary ground state. We include
its negative and the corresponding right correction in $W$ along with the old scalar and fields.
These are one-site terms and scalars. The different blocks have vanishing cross terms as observed
after~\eqref{eq:dyadic}.

Equations~\eqref{eq:expansion}--\eqref{eq:dyadic} apply with $d=2,C=0$ and allowance $\xi$.
In $t^{-2}H(t)$ every bond now equals $-(q/t)(XX+YY)$, with no old direct bonds remaining.
We round fields and scalar with total error at most $\xi$ before dividing the nonscalar
terms by $\ell=q/t$. The rounded scalar remains outside the division as $c_0$.
The total error is at most $4\xi$. The number of sites is $2p-1\le4n-1$. All local
inversions in~\eqref{eq:axes} use fixed nonzero constants. The grid bounds $d_e$ polynomially,
and~\eqref{eq:dyadic} preserves polynomial bounds. This proves Lemma~\ref{lem:xy}.\hfill$\square$

\section{Reducing the rank of an XYZ interaction}\label{sec:rank}

A single polarized spin transmits at most two independent directions at second order.
The energy of a double excitation supplies the third direction at fourth order, but
only for one determinant sign. We first arrange that sign.

\begin{lemma}[{Peng and Wu~\cite[Lemma~4]{PW}}]\label{lem:rank}
A rational XYZ path with arbitrary fields can be simulated to additive ground-energy error
$0<\varepsilon\le1$ by a rational rank-at-most-two XYZ path with a scalar. Each edge expands to at
most seven edges. The strengths and time are polynomial in the input length, an upper bound on the
input magnitudes and $\varepsilon^{-1}$.
\end{lemma}

An incoming scalar can be set aside and added back once to the output scalar.
Both steps use~\eqref{eq:schur}--\eqref{eq:dyadic} with $\xi=\varepsilon/8$.

\subsection{Negative determinant}\label{sec:negative}

The sign change comes from the response between the two ends of a
dimer. For every diagonal bond $J$ with $\det J<0$ we introduce a
separate pair of spins with penalty
\[
 D_e=3YY+ZZ/2-2(Z_1+Z_2)+9I/2.
\]
Its even and odd parity blocks in the orders $00,11$ and $01,10$ are
$\left(\begin{smallmatrix}1&-3\\-3&9\end{smallmatrix}\right)$ and
$\left(\begin{smallmatrix}4&3\\3&4\end{smallmatrix}\right)$.
The zero state is $g=(3|00\rangle+|11\rangle)/\sqrt{10}$, with other energies $1,7,10$. Both mean
spin vectors are $v=(0,0,4/5)$. Let $R_e$ invert $D_e$ off $g$ and vanish on $g$. The real response
is
\[
 K_{ab}=\operatorname{Re}\langle g|\sigma_1^a R_e\sigma_2^b|g\rangle,
 \qquad K=\operatorname{diag}(-3/35,-27/35,9/250).
\]
Parity and reality remove mixed entries. In the odd block the two $X$ vectors are $(1,3),(3,1)$
divided by $\sqrt{10}$, and the $Y$ vectors are $\ii{}(-1,3),\ii{}(3,-1)$ divided by $\sqrt{10}$.
The centered $Z$ vectors coincide, with squared length $9/25$ at energy ten.

For $D=\sum D_e$ the coupling of terminals $l,r$ contributes to $V$ the term
\[
 V_{e,l}+V_{e,r}=\sigma_l^{\mathsf T}(\sigma_1-vI)
         +(\sigma_2-vI)^{\mathsf T}(-2K)^{-1}J\sigma_r .
\]
The two outside matrices have positive determinant. In $S_2$ the cross term is exactly
$\sigma_l^{\mathsf T}J\sigma_r$. The two self terms $-\langle g|V_{e,i}R_e V_{e,i}|g\rangle$,
$i=l,r$, are one-site operators. Their negatives enter $W$ together with all original fields,
the scalar and unchanged bonds. Centering ensures $PVP=0$, and distinct pairs contribute
independently at this order. With $C=0$, formula~\eqref{eq:expansion} gives the claimed accuracy
for this step with simulator $t^{-2}H(t)$. The middle bond has rank two. All full-rank bonds left
in the path have positive determinant.

\subsection{Positive determinant}\label{sec:positive-det}

We now need a third direction without a full-rank physical bond. The
fourth-order construction divides by exchange entries, so on the current
path of $p$ spins we set entries of magnitude below $\xi/(3p)$ to zero at cost
at most $\xi$. For each remaining full-rank bond $(x,y,z)$ with terminals $l,r$, we insert a pair
$(i,j)$ in that order. Write $v(i)=l,v(j)=r$ and use
\[
 \begin{aligned}
 D&=\sum_i n_i+2\sum_{(i,j)}n_i n_j,\\
 A_i&=a_i X_{v(i)}+\ii{} b_i Y_{v(i)},\qquad
 N_i=A_i^*A_i=(a_i^2+b_i^2)I-2a_i b_i Z_{v(i)},\\
 V&=\sum_i (a_i X_{v(i)}X_i+b_i Y_{v(i)}Y_i),\\
 W&=\sum_i N_i+\sum_{(i,j)} c_{ij}X_iX_j .
 \end{aligned}
\]
Single subscripts range over the new spins and round-bracket pairs over the inserted pairs, with
$c_{ij}=0$ on other pairs. The vacuum is the unique ancillary ground state. A single excitation
costs one and two excitations cost $d_{ij}=4$ for a designated pair and $2$ otherwise.
The term $C$ will act only on old spins.

The vector of single-excitation entries of $T$ in~\eqref{eq:schur} is $(A_i)_i$. Thus $S_2=0$, and
parity gives $S_3=0$. The entries of $M-AT$ are the two-excitation amplitudes
$c_{ij}I-A_iA_j-A_jA_i$ with all other entries zero. On the single-excitation sector $QWQ$ has
diagonal $\sum_i N_i$ and off-diagonal entries $c_{ij}I$. Consequently
\begin{equation}\label{eq:fourth}
 \begin{aligned}
 S_4-C&=\sum_i A_i^*N_i A_i+\sum_{i<j}F_{ij},\\
 F_{ij}&=A_i^*N_j A_i+A_j^*N_i A_j+
       c_{ij}(A_i^*A_j+A_j^*A_i)\\
 &\hspace{1em}-d_{ij}^{-1}(c_{ij}I-A_iA_j-A_jA_i)^*
                              (c_{ij}I-A_iA_j-A_jA_i).
 \end{aligned}
\end{equation}
For an undesignated pair on different terminals the positive terms equal $2N_iN_j$ and cancel the
last term. If the terminal is shared every term acts on that terminal alone. For a designated pair
the expression reduces to
\[
 N_iN_j-c_{ij}^2 I/4+c_{ij}(A_i^*A_j+A_j^*A_i)
                  +(c_{ij}/2)(A_i A_j+A_i^*A_j^*).
\]
Its two-site part in $XX,YY,ZZ$ order is $(3c_{ij}a_i a_j,c_{ij} b_i b_j,4a_i b_i a_j b_j)$.
We can therefore realize the desired exchange by setting
\[
 a_i=b_i=1,\qquad c_{ij}=\sqrt{4xy/(3z)},\qquad
 a_j=x/(3c_{ij}),\qquad b_j=y/c_{ij}.
\]
Positivity of the determinant makes the square root real and positive, and the bond is $(x,y,z)$.
The term $C$ contains all unchanged old terms minus every scalar and one-site term
in~\eqref{eq:fourth}, including the shared-terminal
terms. Thus $S_4$ is exactly the intended path. No separated old sites need a direct bond in $C$.
The middle physical edge uses only $ZZ$ and $XX$, and the outside edges use only $XX$ and $YY$.

After applying~\eqref{eq:expansion} at $d=4$, we round the coefficients of $t^{-4}H(t)$
and the scalar to rational values with total error at most $\xi$, preserving every zero direction.
Including the two perturbative steps and truncation the total error is at most $4\xi$. Empty steps
can be skipped. A former negative-determinant bond now uses at most $3+1+3$ edges. All denominators
involving a nonzero exchange entry are polynomially controlled by truncation.

For both simulations we keep scalars as sums of local contributions. All
coefficient formulas per neighborhood have fixed algebraic degree and use a bounded number of
operations per layer. A global bound in~\eqref{eq:dyadic} or~\eqref{eq:projection} is obtained by
enclosing the absolute value of each contribution to additive error at most one and summing integer
upper bounds. Comparisons to grid points can be done exactly by fixed-degree algebraic arithmetic,
or by isolating roots and testing equality. The degree stays bounded because the path degree and
the number of layers are fixed and the shared scale choices are rational. In particular there is no
inversion of an arbitrarily small nonzero rounded bond. Each layer uses polynomially bounded
magnitudes and polynomial bit length. This proves Lemma~\ref{lem:rank}.\hfill$\square$

\section{Encoding an eight-state chain in an XYZ path}\label{sec:encoding}

An arbitrary two-site interaction on eight-state systems must pass through
a single contact between neighboring blocks. We encode a basis of local
observables in occupation probabilities. A block between the two sites
then reads a table of pairs of occupations through its two ends.

\begin{lemma}[{Peng and Wu~\cite[Lemma~5]{PW}}]\label{lem:encoding}
Let $H_8=\sum_e H_e$ be an open chain on $n\ge2$ eight-state sites, with Hermitian nearest-neighbor
matrices having rational real and imaginary parts and $\|H_e\|\le1$. Given rational $0<\rho\le1$, a
rational XYZ path with fields and a scalar on $O(n)$ spins can reproduce $E(H_8)$ to error $\rho$.
Time and coefficient magnitudes are polynomial in input length and $\rho^{-1}$.
\end{lemma}

The weighted blocks, nonnormal moment operator and complex interpolation device are
from Gharibian, Karaiskos and Rudolph~\cite[Secs.~3--5, especially Lemma~4.1]{GKR}.
Rare occupations require large readout coefficients. Following~\cite[Sec.~5]{PW},
we leave some levels unused so that a large positive penalty has small
compression to the encoded space.

\subsection{Occupation spaces}\label{sec:weights}

We first determine which functions of the occupation number can be
realized by local fields. For a block of $p$ spins with positive square
integer weights $w_i$, the penalty on each adjacent pair is
the orthogonal projector onto the direction $\sqrt{w_i}|01\rangle-\sqrt{w_{i+1}}|10\rangle$. This
projector is
\[
 \frac{I-Z_i Z_{i+1}}4+
 \frac{w_i-w_{i+1}}{4(w_i+w_{i+1})}(Z_i-Z_{i+1})
 -\frac{\sqrt{w_i w_{i+1}}}{2(w_i+w_{i+1})}(X_iX_{i+1}+Y_iY_{i+1}).
\]
Let $e_k$ denote the elementary symmetric sums, with $e_0=1$ and zero outside the range, and
$e_k^{(i)}$ the sums omitting $i$. The simultaneous kernel has orthonormal basis
\[
 |k\rangle_w=e_k^{-1/2}\sum_{|S|=k}\left(\prod_{i\in S}\sqrt{w_i}\right)|S\rangle,
 \qquad 0\le k\le p.
\]
Indeed adjacent exchanges connect all strings of a fixed weight and the projectors impose exactly
the indicated ratios. In this basis the compression of $n_i$ has entries $p_{i,k}=w_i
e_{k-1}^{(i)}/e_k$ on its diagonal. At an endpoint of weight one the compression of
$|0\rangle\langle1|=(X+\ii{}Y)/2$ is
\[
 F=\sum_{k=0}^{p-1}f_k|k\rangle\langle k+1|,\quad
 f_k=\frac{e_k^{(i)}}{\sqrt{e_k e_{k+1}}}>0,\quad
 c_k=\prod_{a=0}^{k-1} f_a^2,\quad c_0=1.
\]
Both follow by separating subsets containing $i$.

The available diagonals are easiest to see by mapping $d$ to the
polynomial $\sum_k e_k d_k x^k$. The identity and $n_i$ give
$P(x)=\prod_i(1+w_i x)$ and $w_i x\prod_{j\ne i}(1+w_j x)$. For distinct weights these are a basis
by evaluation at zero and the roots $-1/w_i$. When both endpoints have weight one and all remaining
weights are different and larger, remove one duplicate operator and divide the polynomials by
$1+x$. Applying the distinct-weight argument shows the span is exactly the diagonals satisfying
\begin{equation}\label{eq:constraint}
                   \sum_k \ell_k d_k=0,\qquad \ell_k=(-1)^k e_k.
\end{equation}
These constructions use only fields and a scalar.

\subsection{Reading an eight-dimensional site}\label{sec:data}

Seven unit weights give a data block whose symmetric subspace has
dimension eight. To make its observables accessible at a boundary, we
place at each end facing another site an auxiliary block of $m_0=127$ spins with weights $j^2$
numbered outwards from the data. Across an original edge the order will be data, auxiliary, central
block, auxiliary, data.

Denote by $\bar X,\bar Y,\bar Z$ the compressions of the individual data Pauli matrices, equal to
those of the collective averages. Set
\[
 A=(2+\ii{})I+u_0\bar X+\ii{} v_0\bar Y,\quad
 u_0=5/4,\quad v_0=3/4,\qquad B_k=(A^*)^k A^k .
\]
The $B_k$, $0\le k<64$, are a real basis of the Hermitian $8\times8$ matrices. Indeed
$(2,\pm1)^{\mathsf T}$ are eigenvectors of $u_0 X+\ii{} v_0Y$ with eigenvalues $\pm1$. Their
symmetrized sevenfold products $r_j$ with $j$ minus signs are eigenvectors of $A$ of eigenvalues
$\lambda_j=x_j+\ii{}$, $x_j=3-2j/7$, $0\le j\le7$. All inner products $\langle r_i,r_j\rangle$ are
positive because the one-spin pairings are five or three. Taking the $(r_i,r_j)$
matrix element of a relation $\sum_{k=0}^{63} a_k B_k=0$ and dividing by
$\langle r_i,r_j\rangle$ shows that $\sum_k a_k z^k$ vanishes at every
$\bar\lambda_i\lambda_j=1+x_i x_j+\ii{}(x_i-x_j)$. The product and difference determine both
positive numbers, so these are 64 different nodes. The relation is zero.

To read these moments we need a penalty that is physically available and
a recurrence that can be solved exactly. They differ only at the highest
occupation. At one site let $d\in\{1,2\}$ count its auxiliaries and $\Pi_{a,k}$ denote the occupation projector
on level $k$ of auxiliary $a$. In compressed coordinates the two penalties are
\[
 S(t)=\sum_{a=1}^d(F_a+tA)^*(F_a+tA),\quad
 L(t)=\sum_{a=1}^d(F_a+tA)^*(I-\Pi_{a,m_0})(F_a+tA).
\]
We implement $S$, reserving $L$ for analysis. The auxiliary diagonal $F_a^*F_a$ is available. The
linear term is implemented at the contact by $X_a(2I+u_0\bar X)+Y_a(I+v_0\bar Y)$ with compressed
endpoint operators. On the data
\[
 A^*A=5I+4u_0\bar X+2v_0\bar Y+u_0^2\bar X^2+v_0^2\bar Y^2
                    -(2u_0v_0/7)\bar Z .
\]
Here the collective averages preserve the symmetric space and $[\bar X,\bar Y]=2\ii{}\bar Z/7$. The
square $\bar X^2$ is the compression of $I/7+(6/7)X_1X_2$ by symmetry, and likewise for $Y$. This
realizes every term on the path.

The kernel of $L$ is the image of
\[
 T(t)\psi=\sum_{\mathbf k\in\{0,\ldots,m_0\}^d}
 \frac{(-t)^{|\mathbf k|}}{\sqrt{\prod_a c_{k_a}}}
 A^{|\mathbf k|}\psi\otimes|\mathbf k\rangle .
\]
The equations advance in coordinate $a$ by multiplying by $-tA/f_{k_a}$, consistently in both
coordinates. Normalize by $W=T(T^*T)^{-1/2}$, using the vacuum term to see $T^*T\ge I$. The
positive difference $S-L=t^2\sum_a\Pi_{a,m_0}A^*A$ has compression of order $t^{256}$.

Expand $H_e=\sum_{k,l<64}b^e_{kl} B_k\otimes B_l$ over the reals. On the two facing auxiliaries
prescribe the diagonal table $\Gamma_e$ with values
\begin{equation}\label{eq:table}
 g_{kl}^e=b^e_{kl} c_k c_l t^{-2(k+l)}\quad(k,l<64),\qquad
 g_{kl}^e=0\quad\text{otherwise}.
\end{equation}
Indeed, $c_k t^{-2k}W^*\Pi_{a,k}W$ tends to $B_k$: only zero occupations on the
other auxiliaries survive the limit. We bound the finite error after constructing the readout.

\subsection{Realizing a table of adjacent occupations}\label{sec:table}

The two facing auxiliaries cannot be coupled by an arbitrary diagonal
table on the path. Instead, the endpoints of a central block record the
two occupations in the real and imaginary parts of one complex amplitude.

Let $D_0=(m_0+1)^2=16384$ and $q=D_0+1$. The central block between the auxiliaries has $q$ spins of
weights one at both ends and $j^2$ for $2\le j<q$. Its two endpoints have the same lowering
operator $F_c$. Denote its coefficients by $f'_k,c'_k$, its occupation projectors by $P_k$, and use
its $\ell_k$ in~\eqref{eq:constraint}.

On either facing auxiliary the compression of $2I+Z_{m_0}$ has eigenvalues
$a_k=3-2p_{m_0,k}\in[1,3]$. They strictly decrease. To see this write $b_k=e_k^{(m_0)}$ and
$p_{m_0,k}=w_{m_0}b_{k-1}/(b_k+w_{m_0}b_{k-1})$. The sequence $b$ has $b_k^2>b_{k-1}b_{k+1}$
throughout its positive support. Starting with $(1)$, convolution with $(1,w)$ changes the
difference to
\[
 b_k^2-b_{k-1}b_{k+1}
 +w(b_kb_{k-1}-b_{k-2}b_{k+1})+w^2(b_{k-1}^2-b_{k-2}b_k).
\]
The middle term is nonnegative by decreasing ratios, and on the new support one of the other two is
positive, using zero extension.

To keep the second index from obscuring the first, let
$\beta=\min_{k<m_0}(a_k^2-a_{k+1}^2)/16$. For $0<u\le1$ put
\[
 z_{kl}=u(a_k+\ii{}\beta a_l),\qquad \theta_{kl}=a_k^2+\beta^2a_l^2 .
\]
All $D_0$ numbers $\theta_{kl}$ are distinct. Changing the first index costs at least
$16\beta>8\beta^2$, and the second index is distinguished at fixed first index.

Conditional on the neighboring occupations use $z=z_{kl}$, $B(z)=F_c+zI$ and
\[
 L_c=B(z)^*(I-P_q)B(z),\qquad
 S_c=B(z)^*B(z)+\nu_{D_0}P_{D_0}+\nu_q P_q .
\]
The last two levels enter the diagonal constraint with opposite signs.
We can therefore choose both constants nonnegative so that $F_c^*F_c+\nu_{D_0}P_{D_0}+\nu_qP_q$
satisfies~\eqref{eq:constraint}. If the left side of~\eqref{eq:constraint} for $F_c^*F_c$ is
$b\ne0$, use $\nu_j=-b/\ell_j$ at the one of $D_0,q$ with opposite sign and set the other to zero.
If $b=0$ both constants can vanish.

The contact terms of $S_c$ are obtained from $u(2I+Z_{m_0})X_1$ on the left and $u\beta
Y_q(2I+Z_{m_0})$ on the right, where each auxiliary operator acts on its own side. The term $|z|^2$
is the sum of two single-auxiliary diagonals. Thus no control-to-control edge is required. The
kernel of $L_c$ is spanned by
\[
 T_c(z)=\sum_{r=0}^q (-z)^r |r\rangle/\sqrt{c'_r}.
\]
Appending the corresponding normalized vector while retaining the controls defines an isometry.
The positive difference $S_c-L_c$ has entries $\nu_{D_0}$ and $\nu_q+|z|^2$ only on the last two
levels.

For each edge interpolate $\sum_{r=0}^{D_0-1}y_r\theta_{kl}^r=g_{kl}^e$ at the distinct nodes. A
realizable central readout is
\[
 O_e=\sum_{r=0}^{D_0-1} y_r c'_r u^{-2r}
              (P_r-(\ell_r/\ell_q)P_q).
\]
Each parenthesis satisfies~\eqref{eq:constraint}. Its expectation in the normalized vector,
including the factor $c'_r u^{-2r}$, equals
\begin{equation}\label{eq:readout}
 \frac{\theta_{kl}^r-(\ell_r/\ell_q)(c'_r/c'_q)u^{2(q-r)}\theta_{kl}^q}
      {\sum_{j=0}^q u^{2j}\theta_{kl}^j/c'_j}.
\end{equation}

\subsection{Explicit bounds and order of compression}\label{sec:scales}

The large readout norm alone would give too large a projection loss.
The action on the encoded space is smaller because the levels with large
coefficients have small amplitudes. We keep these two estimates separate.

All block dimensions are fixed. Let $g$ be half the minimum of one and the numbers
$f_k^2,(f'_k)^2$ of the auxiliary and central blocks. We take $B$ to be the ceiling of
$32+D_0+q+g^{-1}$ plus integer upper bounds for the following absolute sums,
rounding up term by term. For a polynomial matrix the sum runs over the
scalar coefficients of every entry and degree.

\begin{itemize}

\item $A^*A$, the polynomials $T,L,S$ in $t$ for each $d$, and the
polynomials $T_c,L_c,S_c$ in $u$ for every control value.
\item The scalars $c_k,c'_r,\ell_r/\ell_q,\nu_{D_0},\nu_q$.
\item The entries of the inverse matrices for the basis $B_k\otimes B_l$
and for the interpolation nodes. For the first take columns in real Hermitian coordinates given by
the diagonal and real and imaginary parts above the diagonal. For the second take the columns
$(\theta_{kl}^r)_{kl}$.

\end{itemize}

Put $\Lambda=B^{16}$. Denote sums over sites or edges by $S_a,S_c,\Gamma,O$, respectively, using
$S_a$ for the sum of the site penalties. Write $W_a$ for the product of the site isometries, $W_c$
for the isometry appending all central vectors, and $J_0$ for appending their vacua. Operators on
smaller systems are tensored with identities as necessary. For $0<t,u\le g/B$ we have
\begin{equation}\label{eq:bounds}
 \begin{aligned}
 S_a&\ge g(I-W_aW_a^*),& S_c&\ge g(I-W_cW_c^*),\\
 \|S_a\|&\le n\Lambda,& \|W_a^*S_a W_a\|&\le n\Lambda t^{256},\\
 \|\Gamma\|&\le n\Lambda t^{-252},& \|\Gamma W_a\|&\le n\Lambda t^{-126},\\
 \|W_a^*\Gamma W_a-H_8\|&\le n\Lambda t^2,& \|W_c-J_0\|&\le n\Lambda u,\\
 \|W_c^*S_c W_c\|&\le n\Lambda u^{2D_0},&
 \|W_c^*O W_c-\Gamma\|&\le n\Lambda t^{-252}u^2,\\
 \|O\|&\le n\Lambda t^{-252}u^{-2D_0+2},&
 \|O W_c\|&\le n\Lambda t^{-252}u^{-D_0+1}.
 \end{aligned}
\end{equation}

For the gap bounds, at zero coupling the truncated operators have positive eigenvalues at least
$2g$. The changes have norm at most $Bt$ or $Bu$ and the kernel dimensions are fixed by the
recursions. Eigenvalue perturbation gives the local gaps. Full penalties dominate the truncated
ones. The site operators act on disjoint sites, and fixing the auxiliary occupations makes the
central penalties act on disjoint blocks. In both cases the sum of the complementary projections
dominates the complement of the common kernel of the truncated operators.
The full penalties need not annihilate that kernel.

For a site, $I\le T^*T\le (1+B^2t^2)I$ by orthogonality of occupations. In particular
$\|(T^*T)^{-1/2}-I\|\le B^2 t^2$ and $\|\Pi_{a,k} W\|\le Bt^k$ by factoring $t^k$ before bounding
the coefficients. These give the residual estimate for $S_a$. The moment $M_k=c_k
t^{-2k}W^*\Pi_{a,k}W$ has norm at most $B^3$. Without normalization its difference from $B_k$ is at
most $B^3t^2$, since every remaining contribution has a further occupation. Normalization costs at
most $2B^5t^2$. Also $\|B_k\|\le B^3$ by the limit. Since $\sum_{kl}|b^e_{kl}|\le B$ by
$\|H_e\|\le1$, replacing the product of two moments by $B_k\otimes B_l$ in the table compression
costs at most $6B^9 t^2$ per edge after summing. Equation~\eqref{eq:table} gives entries bounded by
$B^3t^{-252}$. On the encoded space the action of the table satisfies
\[
 \|\Gamma_e W_a\|\le
 \sum_{k,l<64}|b^e_{kl}|c_kc_l t^{-2(k+l)}B^2 t^{k+l}\le B^5 t^{-126}.
\]
The gain in the power of $t$ matters because only this smaller bound is
squared in the numerator of~\eqref{eq:projection}.

For each control value, the normalized central vector has level-$r$ amplitude at most $Bu^r$ in
absolute value and distance at most $2Bu$ to the vacuum. Telescoping gives the bound on $W_c-J_0$.
The last two amplitudes give the central residual estimate since $|z|^2\le18$.
In~\eqref{eq:readout} the denominator lies between one and $1+B^2u^2$ and $\theta_{kl}^j/c'_j\le
B^2$ by the coefficient bound on $T_c$. Also $c'_r\le1$ as every $f'_k$ is an entry of a
compression of a norm-one operator. Thus~\eqref{eq:readout} differs from $\theta_{kl}^r$ by at most
$2B^5u^2$. We have $\sum_r|y_r|\le B^4 t^{-252}$. The parenthesis in $O_e$ has norm at most $2B$
and norm on the central isometry at most $2B^2u^r$. Multiplication and summation give the remaining
bounds in~\eqref{eq:bounds}.

The site readout fixes the accuracy needed for the central block. We
therefore choose $t$ before $u$, each the largest power of two satisfying its bound:
\[
 t\le\frac{\rho g}{64(n\Lambda)^2},\quad M=n\Lambda t^{-253},
 \qquad u\le\frac{\rho g}{64 M^2},\qquad
 \Delta_a=t^{-253},\quad\Delta_c=u^{-(2D_0-1)}.
\]
For $\Delta_a S_a+\Gamma$, \eqref{eq:projection} has denominator at least $g\Delta_a/2$ because
$4n\Lambda t\le g$. With~\eqref{eq:bounds} the error relative to $E(H_8)$ is bounded by
\[
 2(n\Lambda)^2 t/g+n\Lambda(t^3+t^2)<\rho/8 .
\]
For $\Delta_c S_c+V$, $V=\Delta_a S_a+O$, one has
\[
 \|V\|\le 2M u^{-2D_0+2},\quad \|V W_c\|\le 2M u^{-D_0+1},\quad
 \Delta_c g-2\|V\|\ge\Delta_c g/2 .
\]
The compression of $\Delta_a S_a$ differs from its action with appended vacua by at most
$2Mn\Lambda u$. Consequently~\eqref{eq:projection} and~\eqref{eq:bounds} give total error relative
to $E(\Delta_a S_a+\Gamma)$ at most
\[
 8 M^2 u/g+n\Lambda u+2Mn\Lambda u+M u^2<\rho/4 .
\]
In the physical reduction the central degrees of freedom are thus removed before the site
auxiliaries.

\subsection{Returning to qubits}\label{sec:qubits}

It remains to enforce the occupation spaces and align the axes at the
contacts. Let $V_p$ denote the physical qubit representative of $\Delta_c S_c+\Delta_a S_a+O$ and
let $D_p$ sum the adjacent projectors within the blocks. We bound its gap by a path argument
without forming a block matrix. For a block of length $l$ write a vector
in a fixed occupation sector as $(\sqrt{w(S)}f_S)_S$ with
$w(S)=\prod_{i\in S}w_i$. Each adjacent swap $S\leftrightarrow S'$
at $i,i+1$ contributes
\[
 w(S\cap S')\frac{w_iw_{i+1}}{w_i+w_{i+1}}\,|f_S-f_{S'}|^2
 \ \ge\ \tfrac12 |f_S-f_{S'}|^2 .
\]
Moving the particles to the left takes every string to the same configuration $S_0$
in at most $l^2$ swaps, with no repeated edge. The squared distance to
the kernel is at most $\sum_S w(S)|f_S-f_{S_0}|^2$. Telescoping each
difference and using $\sum_S w(S)\le\prod_i(1+w_i)$ gives the common gap
bound
\[
 g_p=\min_{\text{three block types}}
           \left(2l^2\prod_{i=1}^{l}(1+w_i)\right)^{-1}.
\]
The disjoint sum retains this bound. With $M_p\ge1$ an integer bound on the
absolute coefficient sum of $V_p$, set $\Delta_p=\lceil(2M_p+8M_p^2/\rho)/g_p\rceil$.
Applying~\eqref{eq:projection} to $\Delta_p D_p+V_p$ costs at most $\rho/8$.

Only the auxiliary-to-central contacts mix Pauli axes. We apply one signed coordinate permutation of
determinant one to each data block and its auxiliaries, sending old $Z$ alternately to $X$ and $Y$
as the site index changes. Within a central block send $X,Y$ to the images of its left and right
neighbors' old $Z$, completing a proper rotation with the remaining signed axis. This preserves
diagonality within each group and makes all contacts diagonal.

The constants can be computed uniformly. Elementary symmetric sums use the
coefficient recurrence for $\prod_i(1+w_i x)$, and the block operations
use fixed dimensions and fixed algebraic constants. The inversions for the
moments and the interpolation use fixed nonsingular matrices. The linear systems for representing
diagonals were solved in Section~\ref{sec:weights}. Their coefficients and the powers in the scales
above are independent of $n$ and $\rho$. Magnitudes and time therefore have polynomial bounds,
albeit with large constants and exponents. Round physical coefficients and scalar with total error
at most $\rho/4$, preserving zero coordinates. Together the four errors are less than $\rho$. This
proves Lemma~\ref{lem:encoding}.\hfill$\square$

\section{The eight-state source and the spin thresholds}\label{sec:decision}

The verifier tests the output at just one clock position. This fixes the
accuracy needed first in the clock penalties and then in each spin simulation.

\subsection{The history length in the source gap}\label{sec:source}

We use the open chain of Hallgren, Nagaj and Narayanaswami (HNN), citing
the preprint numbering throughout this subsection. Let $\hist=K+1\ge2$
count configurations, not transitions, in a legal history. The output
expectation is the rejection probability divided by $\hist$; the calculation
preceding (42) gives this expectation and (42) bounds the total \yes{} energy
\cite[p.~22]{HNN}. For verifier error $\varepsilon_v$, the three losses of
$1/8$ in~\cite[pp.~24--25, (44), (46), (47)]{HNN} would give only
$(1-\varepsilon_v)/\hist-3/8$. We follow the correction of Gharibian,
Karaiskos and Rudolph~\cite[Sec.~7.2, footnote~3]{GKR}; see
also~\cite[Sec.~6.1]{PW}.

We take a uniform verifier over a fixed efficiently computable gate set,
amplified to $\varepsilon_v\le1/8$. We choose the coefficients for
initialization, propagation and forbidden configurations in that order,
then compress in reverse order. In each application of~\eqref{eq:projection}
(cf.~\cite[p.~23, (43)]{HNN}),
let $M\ge1$ be an integer upper bound on the norm of the remaining terms,
including previously chosen coefficients. For the scaled complementary
gap $J$ we require
\[
 J>2M+8\hist M^2,\qquad
 \frac{M^2}{J-2M}\le\frac{1}{8\hist}.
\]
The respective lower bounds on $J$ are
\[
 \frac{J_{\rm in}}{\hist},\qquad
 \frac{J_{\rm prop}}{2\hist^2},\qquad J_{\rm pen}.
\]
Here $J_{\rm prop}$ multiplies the half-Laplacian, with off-diagonal
entries $-1/2$ after undoing the gates, as in (45) and (49) of~\cite[pp.~24, 26]{HNN}.
We absorb the common factor of two in the full difference form
of~\cite[p.~15, (19)]{HNN} into this coefficient. On the legal path the first positive eigenvalue is
$1-\cos(\pi/\hist)\ge1/(2\hist^2)$.

For initialization let $V_{\rm hist}$ map an input to its normalized
legal history, and let $P_{\rm init}$ select inputs with zero ancillas.
The initial slice tests every ancilla; the first identity round leaves
correctly initialized ancillas unpenalized~\cite[p.~13]{HNN}. Thus
\[
 V_{\rm hist}^*H_{\rm in}V_{\rm hist}
 \ge \hist^{-1}\sum_{j\ {\rm ancilla}} |1\rangle\langle1|_j
 \ge \hist^{-1}(I-P_{\rm init}).
\]
The initialization penalty vanishes on $P_{\rm init}$, where the compressed
output check is the rejection effect divided by $\hist$. The bound holds
on superpositions. If the verifier needs no ancillas we can supply an
unused zero ancilla, or omit the initialization check.

The first compression is on the whole space, onto $\ker H_{\rm pen}$:
each forbidden configuration incurs at least one penalty. HNN classify the
configurations and describe legal propagation in Sec.~4.2, at the end of
Sec.~4 and in Sec.~5 (Fact~3 and Claim~2) of~\cite{HNN}.

For the illegal configurations we use specifically the compressed type-3
walks of~\cite[Sec.~6.2, (49)]{HNN}. In this compression
the propagation matrix splits into legal paths and walks of locally
undetectable illegal configurations. Mere reachability of a forbidden
configuration would not suffice. The positive input and output checks
preserve configurations and can be omitted on the illegal walks.

In choosing $J_{\rm prop}$ we also impose $J_{\rm prop}\ge2r_{\max}^2$.
Here $r_{\max}$ bounds the polynomial number of surviving rows in any
one walk, counting both ends, so a transition bound must be increased by
one. Starting at a penalized end and undoing the gates, the unscaled form
on $r$ rows is at least
\[
 \frac12\left(\|x_1\|^2+\sum_{j=2}^r\|x_j-x_{j-1}\|^2\right)
 \ge \frac{1}{2r^2}\sum_{j=1}^r\|x_j\|^2 .
\]
Each $x_j$ is the sum of $x_1$ and at most $r-1$ increments, so
Cauchy--Schwarz gives the inequality even for $r=1$. The scaled cost is
at least one before the first projection loss. We impose $J_{\rm pen}-M\ge1$
also for entirely penalized sectors; no positivity of uncompressed
propagation is needed. Sums of local norm bounds suffice for $M$, so the
three nested choices are polynomial. A correctly initialized legal history
has zero expectation of the three penalties. In the \no{} case an illegal
walk costs at least $1-1/(8\hist)$ after projection, whereas legal histories
incur at most three losses. Hence
\[
 E_{\rm YES}\le\frac1{8\hist},\qquad
 E_{\rm NO}\ge\frac7{8\hist}-\frac3{8\hist}=\frac1{2\hist}.
\]

To meet the source norm restriction, we collect each one-site term into
a neighboring bond. Entrywise absolute sums give an integer upper bound,
at least one, on the largest collected norm. We divide the Hamiltonian
and both thresholds by twice this bound. Rational Hermitian approximations
with total norm error at most one eighth of the scaled gap then suffice:
we raise the \yes{} threshold and lower the \no{} threshold by this
amount. The bond norms before rounding are at most $1/2$, so they remain
at most one. Three quarters of the scaled gap remain. We now have the input of
Lemma~\ref{lem:encoding} with thresholds $\alpha<\beta$ and inverse-polynomial
$\delta=\min(1,\beta-\alpha)$. Idle eight-state sites, if needed, make
$n\ge2$ at least the circuit description length. Thus the coefficient bit
lengths, rounding precision and inverse gap are polynomial in $n$.

\subsection{Composition of the spin reductions}

Lemmas~\ref{lem:encoding}, \ref{lem:rank} and~\ref{lem:xy} each cost
$\delta/8$ in source units. We carry each additive scalar once, including
it in $c_0$ rather than multiplying it by the final scale. Thus
\[
 |E(H_8)-\ell E(K)-c_0|\le 3\delta/8.
\]
Thus the polynomial-field XY problem~\eqref{eq:xy} has thresholds
$(\alpha+3\delta/8-c_0)/\ell$ and $(\beta-3\delta/8-c_0)/\ell$ separated
by at least $\delta/(4\ell)$, as in~\cite{PW}.

An error in $E(K)$ now costs $\ell$ times as much in source units.
We therefore use Lemma~\ref{lem:xxz} or the separate constant-ratio
construction of Section~\ref{sec:radius} with $\varepsilon=\delta/(16\ell)$.
Since $E(H_s)+c$ approximates $\mu E(K)$, the scale and offset are
\[
 L_*=\ell/\mu,\qquad c_*=c_0+L_*c.
\]
The error in source units increases by at most $\ell\varepsilon=\delta/16$, so
\[
 |E(H_8)-L_*E(H_s)-c_*|\le 7\delta/16.
\]
The rational thresholds
\[
 a=\frac{\alpha+7\delta/16-c_*}{L_*},\qquad
 b=\frac{\beta-7\delta/16-c_*}{L_*}
\]
preserve the two cases and satisfy $b-a\ge\delta/(8L_*)$. The encoding keeps
seven data spins per source site, and subsequent replacements only insert
spins or expand sites into blocks. Thus $N\ge n$. Both $L_*$ and $N$ are
polynomially bounded in $n$, so the gap is at least inverse polynomial
in $N$. This proves the hardness assertion of Theorem~\ref{thm:xxz}. In particular,
the $s=1$ case with radius one gives the antiferromagnetic spin chain of~\cite{PW}
with field norms at most five.

\section{Fixed repulsion and magnetic confinement}\label{sec:hub}

At fixed repulsion the kinetic cost of a virtual double occupation can
match the energy it saves. We spread its singlet amplitude over nearby
relative positions while keeping the amplitude at contact fixed. This
will give the same exchange in the lower and upper energy bounds.

Our input is the antiferromagnetic chain of Peng and Wu~\cite{PW}, recovered
above. Here $B$ bounds vector norms rather than individual components.
Fix $U$ as in Theorem~\ref{thm:hub} and a rational $0<\eta\le3/2$.

\begin{lemma}[{The fixed-repulsion simulation}]\label{lem:hub}
Let
\[
 \begin{gathered}
 H_{\rm spin}=\sum_{e=1}^{m-1}\sigma_e\cdot\sigma_{e+1}
               +\sum_{j=1}^m f_j\cdot\sigma_j,\\
 m\ge2,\qquad \max_j\|f_j\|_2\le B,\qquad B\ge1.
 \end{gathered}
\]
Given rational data and rational $0<\varepsilon\le1$, we construct a
unit-hopping chain with repulsion $U$, $\max_x\|b_x\|_2\le N^{-3/2+\eta}$
and rational $c$ and $\mu_*>0$ satisfying
\begin{equation}\label{eq:simulation}
              |E_m(\mathcal H_U)+c-\mu_* E(H_{\rm spin})|
                        \le \varepsilon\mu_* .
\end{equation}
The running time, $N, |c|$ and $\mu_*^{-1}$ are polynomially bounded in the input size,
$B,\varepsilon^{-1}$ for fixed $U,\eta$.
\end{lemma}

The spatial construction separates two scales. The width $k$ controls the kinetic energy.
The attenuation $p$ controls the overlap of neighboring wells. Up to factors polynomial in the spin
problem parameters, the gap to higher spatial orbitals is bounded below on the scale $k^{-2}$, the
interwell hopping is $p^2 k^{-2}$, and the spin exchange is $p^4 k^{-3}/U$.
We bound $p$ uniformly in the width to ensure localization. This leaves
us free to make $k$ large enough that the errors in producing the wells
magnetically lie below the exchange.

Two comparisons must resolve this small scale. The amplitude for producing
a double occupation suggests an exchange energy. Sections~\ref{sec:separation}
and~\ref{sec:trial} show that competing states cannot lower it appreciably
and that a trial vector attains it to the required accuracy. Replacing the
scalar potential by a magnetic field can change the quadratic form by more
than the exchange. Sections~\ref{sec:stagger} and~\ref{sec:calibration}
isolate the part of this error that survives on the ordered spins.

\subsection{A positive spatial operator}\label{sec:wells}

We first allow a scalar potential. It must confine the occupied orbitals
and vary slowly enough to be reproduced by an oscillating field. Let
$u\ge\max(2,U,U^{-1})$ be a fixed integer and $X_*$ the least power of two at least
$2^{20}(m+1)(B+1)u/\varepsilon$. In this section use
\[
 \begin{gathered}
 W=X_*^2,\qquad T=1024\log_2 X_*,\qquad k=W^{2\lceil4500/\eta\rceil},\\
 L=k(T+2),\qquad N=2L(m+1)-1 .
 \end{gathered}
\]
Thus $W\ge2^{40}$, $T+2\le X_*$ (check at $2^{20}$ and double), $L\le Wk$, $N\le W^2 k$,
$k^\eta\ge W^{9000}$ and $k\ge W^{6000}$. In particular $W^{-1}\le\varepsilon$. Here $W$ denotes a number and $k$ is
a perfect square.

On physical sites $1,\ldots,N$ we impose zero boundary values at $0,N+1$.
The Dirichlet difference matrix $\mathcal D$ has diagonal two and adjacent entries $-1$.
The centers $\xi_j=2Lj$ and arms are as in Section~\ref{sec:xxz}, except
that the last edges reach the exterior zero values. For a smoother taper we use
\[
 \begin{gathered}
 \theta(t)=3t^2-2t^3,\qquad
 r_i=1-k^{-1}\theta\big(\min(i,L+1-i,k)/k\big),\\
 w_0=1,\qquad w_i=\prod_{a=1}^i r_a,\qquad p=w_L .
 \end{gathered}
\]
The list repeats on the long outer arms. The form of $h$ is the sum of $|z_v-r_i z_u|^2/r_i$ on the outward
directed edges $u\to v$. In particular
\begin{equation}\label{eq:spatial}
 \begin{gathered}
 h=\mathcal D+\operatorname{diag}(v_x)\ge0,\qquad
 |v_x|\le 8/k^2,\qquad |v_{x+1}-v_x|\le 100/k^3,\\
 W^{-1025}\le p\le W^{-512}.
 \end{gathered}
\end{equation}
For the potential bounds put $d_i=1-r_i$. At an ordinary site the excess is
$d_i-d_{i+1}+d_i^2/(1-d_i)$. First and second differences of the $d_i$ have magnitude at most
$2/k^2$ and $12/k^3$, using $\theta'(0)=\theta'(1)=0$, $|\theta''|\le6$, and the constant
continuation at one. At a list junction $d_L=d_1\le3/k^3$ and $d_2\le12/k^3$. A center gives
$-2d_1$ and a midpoint $2d_L/(1-d_L)$. These formulas give the bounds, including the neighbors of a
junction. The product bounds follow from $4^{-(T+2)}\le p\le 2^{-T}$ as in~\eqref{eq:scales}.

Let $C$ insert the $m$ center coordinates and $A$ denote their minimizing
extension. With $\mathcal L$ the $m$-vertex path Laplacian, write
\[
 R_i=\sum_{a=1}^i(w_{a-1}w_a)^{-1},\qquad
 \tau=(2R_L)^{-1},\qquad \tau_o=R_{2L}^{-1},\qquad
 g=1+2\sum_{i=1}^{L-1}w_i^2,\qquad \lambda=\tau/g .
\]
On the longer arms $R_{2L}=(1+p^{-2})R_L$. The same one-dimensional minimization as
in~\eqref{eq:extension} gives
\begin{equation}\label{eq:wells}
 C^*A=I,\qquad hA=C M,\qquad A^*hA=M,\qquad
 M=\tau\mathcal L+\tau_o(e_1 e_1^*+e_m e_m^*).
\end{equation}
On a long outer arm the multiplier of the center value is $w_i(1-R_i/R_{2L})$. The last $k$ terms
of $R_L$ are each at least $1/(16p^2)$, since $w_{L-k}\le4p$. Also $R_L\le L/p^2$. The first $k$
weights are at least $1/4$. In particular
\begin{equation}\label{eq:conductances}
 \begin{gathered}
 k/16\le g\le2L,\qquad p^2/(2L)\le\tau\le8p^2/k,\qquad
 \tau_o\le2p^2\tau,\\
 W^{-2060}/k^2\le\lambda\le W^2 p^2/k^2 .
 \end{gathered}
\end{equation}

Truncation gives orthonormal real orbitals $u_j(x)=w_{|x-\xi_j|}/\sqrt g$ on $I_j=[\xi_j-L+1,\xi_j+L-1]$,
zero elsewhere. Their supports are disjoint and ordered. For the column
matrix $U_0$ we will need the estimates
\begin{equation}\label{eq:approx}
 \|A/\sqrt g-U_0\|\le W^5 p,\qquad
 \|z-AC^*z\|\le 2L\sqrt{\langle z,hz\rangle}.
\end{equation}
For the first bound, $R_i\le i/w_i^2$ and $R_L\ge k/(16p^2)$ imply $w_iR_i/R_L\le16(L/k)p$ for
$i\le L$. The later outer tail is at most $p$. Each entry error before division is at most
$16(L/k)p$, so the Frobenius norm suffices by $Nm/g\le16 W^3$. For the second bound, the difference
vanishes on centers and has energy at most that of $z$ by~\eqref{eq:wells}. On each arm telescope
$z_i-r_i z_{i-1}$ for this difference and apply Cauchy--Schwarz as in~\eqref{eq:coercive}.

\subsection{Occupied orbitals and the current across a cut}\label{sec:cut}

The truncated orbitals approximate the occupied space well in norm.
This alone gives poor relative accuracy for a determinant of nearly
parallel rows. We instead express the determinant as a current.

Let $\Phi$ have real orthonormal columns spanning the subspace of the lowest $m$ eigenvalues of
$h$, counted with multiplicity. Set $K=\Phi^*h\Phi$ and $E_0=\tr K$.
By~\eqref{eq:wells}--\eqref{eq:approx} and min--max,
\begin{equation}\label{eq:orbitals}
 \|K\|\le 12\lambda,\qquad E_0\le W^4p^2/k^2,\qquad
 \lambda_{m+1}(h)\ge(4L^2)^{-1}.
\end{equation}
Indeed the trial space is $\ran  A$ with least singular value of $A$ at least $\sqrt{g/2}$. On its
orthogonal complement the second inequality in~\eqref{eq:approx} bounds the norm itself. There is
strict separation.

There is a real orthogonal choice of basis for which
\begin{equation}\label{eq:rotate}
 \|\Phi-U_0\|\le W^{10}p,\qquad
 \|K-\lambda\mathcal L\|\le W^{14}p\lambda.
\end{equation}
Indeed, with $B_0=A/\sqrt g$ and $Z=\sqrt g\, C^*\Phi$,
\eqref{eq:approx} gives $\|\Phi-B_0 Z\|\le 2L\sqrt{12\lambda}\le W^4p$.
The singular values of $B_0$ lie within $W^5p$ of one. Applying these
bounds to a unit right singular vector of $Z$ gives
\[
 1-W^6p\le\frac{1-W^4p}{1+W^5p}\le\sigma(Z)
 \le\frac{1+W^4p}{1-W^5p}\le1+W^6p .
\]
Multiplying $\Phi$ on the right by the transpose of the orthogonal
polar factor of $Z$ makes $Z$ positive. This gives the first bound and
$\|A^*\Phi/\sqrt g-I\|\le W^{11}p$. Now $(A^*\Phi/\sqrt g)K=(M/g)Z$ by~\eqref{eq:wells}.
The second estimate follows from $\|M/g-\lambda\mathcal L\|\le2p^2\lambda$ and the inverse norm
bound of two. This argument avoids a
loss proportional to $\sqrt{k}$ at the centers.

Let $\phi_x$ be row $x$ of $\Phi$ viewed as a vector, with zero exterior rows. For a logical edge
$e$ define a cumulative mass difference $d_e$ and its contact profile $b_e$ by
\[
 d_e(i)=\sum_{x\le i}(u_e(x)^2-u_{e+1}(x)^2),\quad
 b_e(x)=d_e(x-1)+d_e(x),\qquad S=\sum_x b_e(x)^2 .
\]
The profiles are translates, so $S$ is independent of $e$ (Figure~\ref{fig:contact}). The $d_e$
take values in $[0,1]$, $b_e$ is supported between the first site of $I_e$ and last site of
$I_{e+1}$ inclusive, and
\begin{equation}\label{eq:contact}
 0\le b_e\le2,\quad |\nabla b_e|\le32/k,\qquad k/4\le S\le16L.
\end{equation}
Here and below the differences include zero continuation. Between the centers $d_e(i)\ge1/2$ for
$\xi_e\le i<\xi_{e+1}$, by symmetry, which suffices for the lower bound. The upper bound follows
from the support length $4L-1$, and the difference uses at most two masses of size $1/g$.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=0.341cm,y=2.2cm,font=\small]
 \draw[black,densely dotted] (10,0.5)--(50,0.5) (10,1)--(50,1);
 \draw[black] (10,1.1)--(10,0)--(50,0);
 \foreach \x in {10,20,30,40,50}{
   \draw[black] (\x,0)--(\x,-.035) node[below,black] {$\x$};}
 \foreach \y in {0,0.5,1}{\node[left] at (10,\y) {$\y$};}
 \node[right] at (50,0) {$x$};
 \draw[black,line width=1.15pt] plot coordinates {
(10,0.000000) (11,0.021007) (12,0.027437) (13,0.044068) (14,0.078342) (15,0.139275)
(16,0.247601) (17,0.440179) (18,0.706979) (19,0.923401) (20,1.000000) (21,0.923401)
(22,0.706979) (23,0.440179) (24,0.247601) (25,0.139275) (26,0.078342) (27,0.044068)
(28,0.027437) (29,0.021007) (30,0.000000)
 };
 \draw[black,line width=1.15pt] plot coordinates {
(30,0.000000) (31,0.021007) (32,0.027437) (33,0.044068) (34,0.078342) (35,0.139275)
(36,0.247601) (37,0.440179) (38,0.706979) (39,0.923401) (40,1.000000) (41,0.923401)
(42,0.706979) (43,0.440179) (44,0.247601) (45,0.139275) (46,0.078342) (47,0.044068)
(48,0.027437) (49,0.021007) (50,0.000000)
 };
 \draw[black,line width=1.25pt,dash pattern=on 4pt off 2pt] plot coordinates {
(10,0.000000) (11,0.001679) (12,0.005550) (13,0.011265) (14,0.021047) (15,0.038438)
(16,0.069356) (17,0.124320) (18,0.215996) (19,0.346290) (20,0.500000) (21,0.653710)
(22,0.784004) (23,0.875680) (24,0.930644) (25,0.961562) (26,0.978953) (27,0.988735)
(28,0.994450) (29,0.998321) (30,1.000000) (31,0.998321) (32,0.994450) (33,0.988735)
(34,0.978953) (35,0.961562) (36,0.930644) (37,0.875680) (38,0.784004) (39,0.653710)
(40,0.500000) (41,0.346290) (42,0.215996) (43,0.124320) (44,0.069356) (45,0.038438)
(46,0.021047) (47,0.011265) (48,0.005550) (49,0.001679) (50,0.000000)
 };
 \node[black,above] at (20,1.03) {$g u_1(x)^2$};
 \node[black,above] at (40,1.03) {$g u_2(x)^2$};
 \node[black,above] at (30,1.03) {$b_1(x)/2$};
\end{tikzpicture}
\caption{Two disjoint model orbitals and the contact profile on their common
segment. The dashed curve is obtained by accumulating the difference of the
two probability masses. It reaches its maximum between the wells, where both
model densities vanish. Lines join the discrete values for $m=3$, $k=4$, $L=10$
and $N=79$. These small parameters illustrate the identities only.}
\label{fig:contact}
\end{figure}

For all cuts $0\le i\le N$,
\begin{equation}\label{eq:flux}
 \left\|\phi_i\wedge\phi_{i+1}-
       \lambda\sum_{e=1}^{m-1}d_e(i)\, e_e\wedge e_{e+1}\right\|
                  \le W^{18}p\lambda .
\end{equation}
The $e_j$ are the standard orbital vectors. Indeed, $h\Phi=\Phi K$ implies the exact identity
\[
 \phi_i\wedge\phi_{i+1}=-\sum_{x\le i}\phi_x\wedge(\phi_x K).
\]
To obtain the identity, subtract $\phi_{i-1}\wedge\phi_i$ from $\phi_i\wedge\phi_{i+1}$ using the
row recurrence. The difference is $-\phi_i\wedge(\phi_iK)$, and the left boundary term vanishes.
With $U_0,\lambda\mathcal L$ substituted on the right, each nonzero row has a single coordinate,
giving the displayed oriented sum. The substitution error is at most $m(\|K-\lambda\mathcal
L\|+8\lambda\|\Phi-U_0\|)$ by Cauchy--Schwarz over rows and $\|\Phi\|_F=\|U_0\|_F=\sqrt m$.
Approximating the two rows separately on the left would lose the small factor $\lambda$. Summing
the current across a cut preserves it because every term contains $K$.

\subsection{Ordered spins and the amplitude of a double occupation}\label{sec:collision}

On a path, two electrons can exchange their order only by passing
through a double occupation. The current estimates the amplitude of
precisely these hops. In the $m$-electron exterior power of
$\mathbb C^N\otimes\mathbb C^2$ we order modes by site, with up before down. Let
\[
 F=d\Gamma(h\otimes I_2),\quad D=\sum_x n_{x\uparrow}n_{x\downarrow},
 \quad \mu=\frac{\lambda^2 S}{2U}.
\]
In first quantization $D$ counts equal-position pairs. The bounds on
$\lambda$ and $S$ in~\eqref{eq:conductances} and~\eqref{eq:contact}, with
$U,U^{-1}\le W$, give
\begin{equation}\label{eq:exchange}
                      W^{-4140}/k^3\le\mu\le W^8p^4/k^3.
\end{equation}
On positions $x_1<\dots<x_m$ and spins $\boldsymbol\alpha$ in that order, give $Jz$ the coefficient
$\det(\Phi_{x_1,\dots,x_m})z_{\boldsymbol\alpha}$, where the subscript selects rows. Set it to zero
on all double occupations. This is an isometry by Cauchy--Binet. Replacing $\Phi$ by $U_0$ gives
$J_0$, the product of one electron per orbital in spatial order. Telescoping the exterior powers
gives $\|J-J_0\|\le mW^{10}p$. The exclusion of double occupations ensures that every allowed
adjacent hop keeps the spin order and has the spinless sign. The spatial determinant is an exact
eigenstate of the spinless free Hamiltonian. Thus
\begin{equation}\label{eq:outgoing}
 DJ=0,\qquad FJ=E_0J+A_{\rm col},\qquad DA_{\rm col}=A_{\rm col}.
\end{equation}

Let $s_e$ contract spin coordinates $e,e+1$ with the normalized bra
$(\langle\uparrow\downarrow|-\langle\downarrow\uparrow|)/\sqrt2$, leaving the other coordinates in
order. Put $P_e=s_e^*s_e=(I-\sigma_e\cdot\sigma_{e+1})/4$. Whenever $b_e(x)\ne0$ let $J_{e,x}$
insert a double occupation at $x$ and fill all the orbitals of $U_0$ except $e,e+1$ once, assigning
the remaining spins in order. This is an isometry because the spectator supports avoid $x$.
With the pair ordered up then down, the model collision map is
\[
 A_0=-\sqrt2\lambda\sum_{e,x} b_e(x)J_{e,x}s_e .
\]
Zero summands are omitted. Distinct $x$ give different double sites. At the same $x$, distinct $e$ have
different occupied spectator intervals after deletion of that double. For $m=2$ there
is just one edge and the spectator space is the vacuum. Orthogonality gives
the Gram identity below; we next prove the two norm bounds.
\begin{equation}\label{eq:double}
 \begin{gathered}
 A_0^*A_0=2\lambda^2 S\sum_e P_e,\\
 \|A_{\rm col}-A_0\|\le W^{24}p\sqrt\mu,\qquad
 \|A_{\rm col}\|+\|A_0\|\le W^3\sqrt\mu .
 \end{gathered}
\end{equation}

\step{Sign of the collision amplitude} The two incoming determinants add in
the ordered basis. For a double site $x$ and $m-2$ distinct spectator
positions $Y$ avoiding $x$, write $j=1+\#\{y\in Y:y<x\}$. The outgoing vector at this configuration
is $-\sqrt2\,s_j z$ times the sum of the two spatial determinants obtained by inserting $x-1,x$ or
$x,x+1$ into $Y$ in order. Exterior rows outside the interval and determinants with repeated rows
give zero. In either incoming pair $\uparrow\downarrow$ hops with coefficient $-1$ and
$\downarrow\uparrow$ with $+1$ by the mode convention. The two inserted rows can be moved to the
front by an even permutation of sign $(-1)^{2(j-1)}=1$.

For each of the two determinants the spatial vector over $Y$ is the exterior image under
$\bigwedge^{m-2}\Phi$ of the signed complementary minors of its two rows, then restricted to $Y$
avoiding $x$. Complementation here sends $e_i\wedge e_j$ with $i<j$ to the wedge of the remaining
basis vectors with the sign of the permutation moving $i,j$ to the front. This follows by expansion
along the first two rows. Since the orbitals are real, this signed
coordinate map requires no conjugation of the minors. Complementation and the exterior power are
isometries, and restricting the output cannot increase its norm.
Neighboring indices have positive sign.
Substituting~\eqref{eq:flux} and then $U_0$ therefore costs at most
\[
              W^{18}p\lambda+m^2 W^{10}p\lambda
\]
in spatial norm per determinant. The second substitution changes at most
$m-2$ isometric factors on a vector of norm at most $m\lambda$.
For unit spin input, multiplication by the corresponding $s_j$ is
contractive on the orthogonal outputs indexed by $Y$. Each surviving
model term has exactly $e-1$ spectators on the left, so $j=e$.
Adding the two incident cuts and summing squares over double sites costs
\[
 \frac{2\sqrt2\sqrt N\lambda}{\sqrt\mu}=4\sqrt{NU/S}\le8W^{3/2},
\]
since $N\le W^2k$, $S\ge k/4$ and $U\le W$. Thus
\[
 \frac{\|A_{\rm col}-A_0\|}{\sqrt\mu}
 \le 8W^{3/2}(W^{18}+W^{12})p\le W^{24}p .
\]
This proves the second estimate of~\eqref{eq:double} for arbitrary spin superpositions.
The last follows from the first two.

The intended spin fields come from the one-body field $\mu f_j$ on $I_j$,
zero elsewhere. Its lift $V$ to $m$ particles has norm at most $mB\mu$ and
compresses exactly under $J_0$. The replacement costs at most
$2\|V\|\,\|J-J_0\|$, so
\begin{equation}\label{eq:magnetic}
 \|V\|\le W^2\mu,\quad
 \|J^*VJ-\mu\sum_j f_j\cdot\sigma_j\|\le W^{15}p\mu.
\end{equation}
Define the logical matrix
\[
 M_{\rm sp}=\mu\left(H_{\rm spin}-(m-1)I\right).
\]
By~\eqref{eq:double}--\eqref{eq:magnetic},
\begin{equation}\label{eq:logical}
 \|J^*VJ-U^{-1}A_{\rm col}^*A_{\rm col}-M_{\rm sp}\|
      \le W^{30}p\mu,\qquad \|M_{\rm sp}\|\le W^3\mu .
\end{equation}
Indeed, replacing the collision Gram matrix after division by $U$ costs at most
$U^{-1}\|A_{\rm col}-A_0\|(\|A_{\rm col}\|+\|A_0\|)\le W^{28}p\mu$.
Now $-A_0^*A_0/U=-4\mu\sum_e P_e=\mu\sum_e(\sigma_e\cdot\sigma_{e+1}-I)$. In particular the
exchange has antiferromagnetic sign. The matrix in~\eqref{eq:logical} will be justified
variationally. Replacing an energy denominator by $U$ based only on large repulsion would not be
valid here.

\subsection{Separation from competing states}\label{sec:separation}

The collision estimate concerns the ordered-spin space only. To exclude
lower energies elsewhere, we reserve a small fraction of the repulsion.
Let $\rho=W^{-8}$ and $G=F+UD+k^{-2}I$. On $y\perp\ran J$ we claim, in quadratic form,
\begin{equation}\label{eq:separate}
      F+\rho UD-E_0 I\ \ge\ W^{-50}G.
\end{equation}
Exciting a higher orbital already costs kinetic energy. In the model
orbitals $U_0$, every occupation pattern of $m$ particles outside the
one-per-orbital space has a doubly occupied orbital. The trace estimate below controls the
possibility that even a small high-orbital component could cancel those double occupations in
physical space.

First we prove $F+\rho UD\ge W^{-40}k^{-2} I$ on the complement of $J$.
For a unit counterexample $y$ let $z$ be its projection onto
$\bigwedge^m(\ran\Phi\otimes\mathbb C^2)$ and $r=y-z$. This band
projection commutes with $F$, whereas the ordered-spin code need not be
invariant under $F$ by~\eqref{eq:outgoing}. By~\eqref{eq:orbitals} and
$\rho U\ge W^{-9}$,
\[
  \|r\|\le2LW^{-20}/k\le W^{-18},\qquad
  \|D^{1/2}y\|\le W^{-15}/k.
\]
Replacing the orbitals $\Phi$ in $z$ by $U_0$ gives $z_0$ of the same norm with $\|z-z_0\|\le
W^{11}p$. Using $J^*y=0$ only in the last comparison gives
\[
 \|J_0^*z_0\|\le\|J_0-J\|\,\|z_0\|+\|z_0-z\|+\|r\|
 \le 2W^{11}p+W^{-18}\le W^{-17}.
\]

We record a discrete trace inequality. On any antisymmetric $m$-particle vector $v$, with
$\nabla_i$ the zero-extended difference in position coordinate $i$,
\begin{equation}\label{eq:trace}
 \|D^{1/2}v\|^2\le
    2m^2\|v\|\left(\sum_i\|\nabla_i v\|^2\right)^{1/2}.
\end{equation}
For one pair fix the other coordinates and spins, and telescope the squared modulus in one
coordinate up to the position of the other. The result is at most twice the product of the slice
norm and its difference norm. Cauchy--Schwarz over slices followed by summation over pairs
gives the claim. Also
$\sum_i\|\nabla_i v\|^2\le\langle v,Fv\rangle+8m\|v\|^2/k^2$ by~\eqref{eq:spatial}. It follows that
the gradient sum for $r$ is at most $(W^{-40}+8mW^{-36})/k^2$.
Its square root is at most $W^{-16}/k$ and $\|D^{1/2}r\|\le
W^{-14}/\sqrt k$.

For the replacement $z-z_0$ we need a factor $k^{-1/2}$ uniformly in $k$. By~\eqref{eq:spatial},
\eqref{eq:orbitals} and the one-coordinate telescoping estimate, every unit vector in $\ran \Phi$
has squared sup norm at most $2\sqrt{12\lambda+8/k^2}$. The row norms
are therefore at most $4/\sqrt k$, and the same holds for $U_0$ by disjointness
and~\eqref{eq:conductances}. In the first-quantized tensor representation, restricting two
positions to equality after applying two one-particle maps has norm bounded by the maximum row norm
of one map times the operator norm of the other. Indeed fix the output of the latter at $x$, use
the row bound for the former at $x$, and sum squares over $x$. Tensoring the position maps with the
spin identity preserves the bound. We telescope the $m$ factors from $\Phi$ to $U_0$
on the full tensor product before restricting the input to the alternating space.
Even for $m=2$ each summand leaves at least one member of the tested pair unchanged.
We apply the row bound to that member and use~\eqref{eq:rotate} in
operator norm for the changed factor, wherever it lies. Summing over pairs gives
$\|D^{1/2}(z-z_0)\|\le W^{16}p/\sqrt k$.

In the $U_0$ orbital space the compression of $D$ is the sum of orbital double-occupation
projections weighted by $\sum_x u_j(x)^4\ge1/(2L)$. This follows by applying the two annihilators
at $x$, since only one orbital has support there. With $m$ particles on $m$ orbitals the
simultaneous kernel is precisely the one-per-orbital space $J_0$. Hence
\[
 \|D^{1/2} z_0\|^2 \ge (\|z_0\|^2-\|J_0^*z_0\|^2)/(2L)\ge1/(4L).
\]
On the other hand the triangle inequality gives
\[
 \|D^{1/2}z_0\|\le W^{-15}/k+(W^{-14}+W^{16}p)/\sqrt k
                        <1/(2\sqrt L)
\]
by $L\le Wk$. This contradiction proves the first lower bound. Half of it covers $E_0$ and
$W^{-50}k^{-2}$ by~\eqref{eq:orbitals}. Since $\rho/2\ge W^{-50}$, the other
half of $F+\rho UD$ covers the remaining terms
of~\eqref{eq:separate}.

\subsection{A trial state extending the collision amplitude}\label{sec:trial}

Separation limits the energy gain from collisions. To attain the gain
in~\eqref{eq:logical} at fixed $U$, we must realize the prescribed double
amplitude while paying very little kinetic energy. For every
unit spin vector $z$ there is $y\perp\ran J$ with
\begin{equation}\label{eq:trial}
 \begin{aligned}
 Dy&=-A_0z/U,&
 \|y\|^2&\le W^{12}\sqrt{k}\,\mu,\\
 \langle y,Fy\rangle&\le W^{16}\mu/\sqrt k,&
 \langle y,Gy\rangle&\le W^{18}\mu.
 \end{aligned}
\end{equation}
Concentrating the trial pair on the diagonal would cost too much.
We spread it over distance $R=\sqrt k$ in the relative coordinate using
\[
 \zeta_e(x,x')=\min(b_e(x),b_e(x'))\max(0,1-|x-x'|/R).
\]
This symmetric function has diagonal $b_e$ and avoids the spectator intervals in both variables.
We multiply it by the normalized spin singlet. In the normalized first-quantized antisymmetric
convention the coefficient on the double at $x$ is exactly $b_e(x)$, since the normalized up-down
determinant there has the same spin singlet. We insert this pair with the remaining orbitals of $U_0$
carrying spins $s_e z$, placing the pair in its spatial interval. This is the tensor product
identification of the exterior spaces of disjoint, ordered regions. Equivalently, wedge the
occupied spectator vectors on the two sides of the pair. Call the result $Y_e$. Then $D Y_e=\sum_x
b_e(x)J_{e,x}s_e z$.

With the difference norm including the two exterior edges, we obtain
\[
 \|\zeta_e\|^2\le 3RS,\qquad
 \|\nabla_1\zeta_e\|^2+\|\nabla_2\zeta_e\|^2\le W^4 S/R .
\]
For the first, sum over $x'$ at each $x$. For the second, a difference changes the minimum by at
most $32/k$ and the tent by at most $1/R$. There are at most $2(4L+2)(2R+3)$ potentially nonzero
differences in the two directions, each at most $32/k+2/R$, giving the bound by~\eqref{eq:contact}. Thus the pair
energy is at most $W^5 S/R$ by~\eqref{eq:spatial}.

For a spectator $u_j$ the difference norm squared is at most $W^2(k^{-2}+p^2/k)$, including the two
ends of its support. Indeed consecutive uncut weights differ by at most $w_{i-1}/k$ and
$w_{L-1}\le2p$.
Consequently each spectator has $h$-energy at most $W^3/k$. Even this weaker bound suffices because
$R/k=1/R$. The expectation of $F$ on $Y_e$ is the sum of the pair and spectator contributions with
the corresponding norm factors. Hops changing the particle count in any of the disjoint regions
have zero expectation, and on a singly occupied spectator orbital the compression is scalar in
spin. Hence $\|Y_e\|^2\le3RS$ and
\[
 \langle Y_e,FY_e\rangle\le W^5 S/R+(m-2)(W^3/k)3RS\le W^6 S/R .
\]

Let $y'=(\sqrt2\lambda/U)\sum_e Y_e$ and $y=(I-JJ^*)y'$. Since $DJ=0$,
the prescribed double is unchanged. Different $Y_e$ need not be orthogonal.
The triangle inequality for the norm and for the seminorm induced by $F$,
with $2\lambda^2 S/U^2=4\mu/U$, gives
\[
 \|y'\|^2\le 12m^2R\mu/U,\qquad
 \langle y',Fy'\rangle\le 4m^2 W^6\mu/(UR).
\]
By~\eqref{eq:outgoing}, $\|F^{1/2}JJ^*y'\|\le\sqrt{E_0}\|y'\|$.
Thus the extra squared cost is controlled by $E_0R\le W^4p^2/R^3$.
Finally $Dy$ lies in the eigenvalue-one space, so
$U\langle y,Dy\rangle=\|A_0z\|^2/U\le4(m-1)\mu$ by~\eqref{eq:double}.
These bounds give~\eqref{eq:trial}.

\subsection{Magnetic confinement with a long period}\label{sec:stagger}

We must produce a well of depth $k^{-2}$ using only a traceless field.
A field of period two would require amplitude of order $k^{-1}$. Increasing
the period to $\ell$ reduces the required amplitude to order $1/(k\ell)$.
The price is a change of variables of size $\alpha=\ell/k$. An
error linear in $\alpha$ on the occupied space can exceed the entire exchange.
We will compute that error and cancel it using one longitudinal field per well.
The remaining energy error is quadratic in $\alpha$.

We choose the period so that this quadratic error is smaller than the exchange:
\[
 d=32/k^2,\qquad \ell=\sqrt k/W^{2200},\qquad
 \alpha=\ell/k,\qquad k\alpha^2=W^{-4400}.
\]
Here $\ell$ is an integer divisible by four. For $0\le x<\ell$ set
\[
 t_x=4\min(x,\ell-x)/\ell-1,\qquad
 r_0=0,\qquad r_{x+1}-r_x=t_x .
\]
In this subsection $r$ is a periodic sequence, distinct from the arm
ratios. Extend both sequences periodically. The slopes sum to zero, and
\[
 |r_x|\le\ell,\quad |t_x|\le1,\quad |t_x-t_{x-1}|=4/\ell,\quad
 \kappa=\ell^{-1}\sum_{x=0}^{\ell-1}t_x^2=\tfrac13+\tfrac{8}{3\ell^2}.
\]
The last identity follows by summing squares on each half-period.
The envelope $b(x)$ below is scalar, distinct from the contact profile
$b_e$ and the physical vector field $b_x$. With $v$ from~\eqref{eq:spatial} set
\[
 \begin{gathered}
 b(x)=\sqrt{(d-v_x)/\kappa},\qquad a_x=r_x b(x),\\
 \omega_x=-[(2+d)a_x-a_{x-1}-a_{x+1}],\qquad T_x=I+a_x Z .
 \end{gathered}
\]
Extend $b$ constantly to $0,N+1$ before forming $a$ there. This convention
does not change the zero boundary condition on wave functions. We have
\[
 b(x)\le 12/k,\quad |b(x+1)-b(x)|\le 40/k^2,\quad
 |a_x|\le12\alpha,\quad |\omega_x|\le 200/(k\ell).
\]
Indeed $24/k^2\le d-v_x\le40/k^2$, so $|\nabla(b^2)|\le300/k^3$ and
division by the sum of adjacent envelope values gives the difference bound.
In $\omega_x$ the slope change costs at most $48/(k\ell)$, moving the two
envelope values to the central site costs $80\ell/k^2$, and the offset
costs $384\ell/k^3$. Their sum fits the stated bound since $\ell^2\le k$
and $k\ge W^{6000}$.

Let $T_b$ multiply by $T_x$ and put $h_b=\mathcal D+dI+\operatorname{diag}_x
(\omega_x Z)$ with spin identities understood. Define $R_b=T_b h_b T_b-h$.
We first prove the quadratic form bound
\begin{equation}\label{eq:scalar}
             \pm R_b\le W\alpha(h+k^{-2}I).
\end{equation}
In the difference form the edge weights are $T_xT_{x+1}$, including the two
boundary edges. They differ from $I$ by at most $30\alpha$. The remaining
multiplication at $x$ is
\[
 T_x[(2+d+\omega_x Z)T_x-T_{x-1}-T_{x+1}]
       =T_x(d+a_x\omega_x).
\]
The linear terms cancel. Since $|a_x\omega_x|\le2400/k^2$, replacing the
outer $T_x$ by $I$ costs at most $30000\alpha/k^2$ pointwise. We must compare
$d+a_x\omega_x$ to $v_x$ in form.

\step{Averaging the square of the slope}
Write $\nabla a_x=a_{x+1}-a_x$. For a spinor $\psi$ set
$u_x=\|\psi_x\|^2$, with $u_0=u_{N+1}=0$. Summation by parts gives
\[
 -\sum_{x=1}^N a_x\omega_x u_x
 =d\sum_{x=1}^N a_x^2u_x+
 \sum_{x=0}^N\big[(\nabla a_x)^2 u_x+
                 a_{x+1}(\nabla a_x)(u_{x+1}-u_x)\big].
\]
Here $|\nabla a_x-t_x b(x)|\le40\alpha/k$, so $|\nabla a_x|\le13/k$.
Replacing the square by $t_x^2 b(x)^2$ costs at most
$1000\alpha\|\psi\|^2/k^2$. The sequence $t_x^2-\kappa$ has partial sums
bounded by $\ell$ starting at zero. Thus replacing $t_x^2$ by $\kappa$
costs at most $\ell\sum_{x=0}^N|\nabla(b(x)^2u_x)|$.
Since $\sum|\nabla u|\le2\|\psi\|\|\nabla\psi\|$, this is at most
$\ell(300\|\psi\|^2/k^3+288\|\psi\|\|\nabla\psi\|/k^2)$.
The mixed term costs at most $312\alpha\|\psi\|\|\nabla\psi\|/k$ and
$da_x^2\le4608\alpha^2/k^2$. With $\kappa b(x)^2=d-v_x$, the total
scalar error is therefore bounded by
\[
 10^4\alpha\big(k^{-2}\|\psi\|^2+
             k^{-1}\|\psi\|\|\nabla\psi\|\big).
\]
Together with $\mathcal D\le h+8k^{-2}I$ this proves~\eqref{eq:scalar}.
The argument also holds in the presence of spectator coordinates.
In particular $\mathcal T$ below is invertible since $12\alpha<1$.

\subsection{Cancelling the first-order error on ordered spins}\label{sec:calibration}

The one-particle form estimate is too large on the scale of exchange.
What matters to first order is its compression to the spin space, including
the change of metric on the spectator particles. We no longer need the
minimizing extension $A$. From now on write
$A=T_b-I$, $\mathcal T=\bigwedge^m T_b$, and let $A_i,h_i$ act on
particle $i$ in first quantization. The metric factors are $M_i=(T_b^2)_i$ and
$M_{\ne i}=\prod_{j\ne i}M_j$. All products of distinct $M_i$ differ from
the identity by at most $W^2\alpha$. After subtracting the linear part
$2\sum_i A_i$ over the same indices as well, the bound is $W^4\alpha^2$.
These estimates follow by the binomial expansion since
$\|A\|\le12\alpha$ and $30m\alpha<1/2$. The same first bound holds for
$\|\mathcal T-I\|$.

We first add the fields $\omega_x e_z$ to the programming fields of
\eqref{eq:magnetic}. With the shift $(2+d)m-E_0$, congruence
by $\mathcal T$ gives $F+UD-E_0 I+V+\mathcal R_0$, where
\begin{equation}\label{eq:multi}
 \begin{aligned}
 \mathcal R_0={}&\sum_i\big[(R_b)_i M_{\ne i}+h_i(M_{\ne i}-I)\big]\\
 &+(UD-E_0 I)(\mathcal T^2-I)+\mathcal T V\mathcal T-V .
 \end{aligned}
\end{equation}
Indeed $D$ commutes with $\mathcal T$ and factors on different coordinates
commute. The absolute form of the sum is bounded by
$2W\alpha(F+mk^{-2}I)+W^2\alpha F$ by~\eqref{eq:scalar}. The remaining
terms cost at most $W^2\alpha(UD+E_0I+3\|V\|I)$. In particular
$\pm\mathcal R_0\le W^5\alpha G$.

\begin{lemma}[Compression of the linear error]\label{lem:linear}
Let $\{B,C\}=BC+CB$. Define the one-particle operator
$Q=R_b-\{h,A\}$ and the logical operator $L_b=J^*d\Gamma(Q)J$. Then
\[
 \begin{gathered}
 \|J^*\mathcal R_0J-L_b\|\le W^{15}\alpha^2/k^2,\\
 L_b=\beta_0 I+\sum_{j=1}^m\beta_j Z_j,\qquad
 \sum_{j=0}^m|\beta_j|\le W^6\alpha/k^2 .
 \end{gathered}
\]
\end{lemma}
\begin{proof}
We retain $(R_b)_i$ in full. Only its spectator product is replaced by $I$.
By~\eqref{eq:scalar} and $J^*FJ=E_0I$ this costs at most
$W^3\alpha^2(E_0+m/k^2)$. The term containing $D$ vanishes on compression.
Linearizing the remaining metric products costs at most $2W^4\alpha^2 E_0$.
The field correction costs at most $3W^2\alpha\|V\|$, bounded by
$3W^{12}\alpha^2/k^2$ since $\mu\le W^8/k^3$ and $\alpha\ge1/k$.
The retained metric terms are
\[
 2\sum_{i\ne j}h_i A_j-2E_0\sum_j A_j
 =\left\{F-E_0I,\sum_j A_j\right\}-\sum_i\{h_i,A_i\}.
\]
The first anticommutator has zero compression. By~\eqref{eq:outgoing},
$(F-E_0I)J$ has a double and $\sum_j A_j$ preserves the subspace without
doubles. The second anticommutator removes precisely the equal-index
terms. Omitting the shift in~\eqref{eq:multi} would leave the extra
term $2E_0 d\Gamma(A)$ before compression.

To identify the part accessible to magnetic fields, let $g_b=\mathcal D+dI$
and $\Omega=\operatorname{diag}_x(\omega_x Z)$. Expanding $(I+A)(g_b+\Omega)(I+A)$ shows that
\[
 \begin{aligned}
 Q&=Q_0\otimes I_2+\operatorname{diag}_x(q_x Z),\\
 Q_0&=\operatorname{diag}(d-v_x+2a_x\omega_x)
                   +\operatorname{diag}(a)\,g_b\,\operatorname{diag}(a),\\
 q_x&=(1+a_x^2)\omega_x+2a_x(d-v_x).
 \end{aligned}
\]
Here $Q_0$ is tridiagonal. On the no-double space its allowed hops preserve
the spin order, hence its compression is the scalar
$\beta_0=\tr(\Pi Q_0)$ for $\Pi=\Phi\Phi^*$. If the ordered positions
$X_1<\cdots<X_m$ have probabilities $\det(\Phi_{X_1,\ldots,X_m})^2$, then
$\beta_j=\mathbb E[q_{X_j}]$. This proves the stated form. Its norm equals
$\sum_{j=0}^m|\beta_j|$ by choosing the signs of the spins. The bound now
follows from $\pm\mathcal R_0\le W^5\alpha G$ and
$J^*GJ=(E_0+k^{-2})I$.
\end{proof}

A field on well $j$ acts on ordered spin $i$ with weight
$P_{ij}=\Pr[X_i\in I_j]$. Let $B_{\rm bad}$ project onto configurations
without exactly one electron per interval. Since $B_{\rm bad}J_0=0$,
their probability is at most $\|J-J_0\|^2$. On the complementary event
$X_i\in I_i$ for every $i$. Even if some sites lie outside the intervals,
$\sum_{j\ne i}P_{ij}\le1-P_{ii}$. Hence in maximum absolute row sum
$\|P-I\|_\infty\le2\|J-J_0\|^2<1/2$ and $\|P^{-1}\|_\infty\le2$.
The required correction is therefore
\[
 (\gamma_j)_{j=1}^m=-P^{-1}(\beta_i)_{i=1}^m,\qquad
 \max_j|\gamma_j|\le 2W^6\alpha/k^2 .
\]
A longitudinal field $\gamma_j e_z$ on $I_j$ gives a many-body term $V_c$
with $J^*V_cJ=-\sum_j\beta_j Z_j$ and $\|V_c\|\le W^8\alpha/k^2$.
This inversion accounts for particles outside their model intervals, whose
probability alone need not be small enough on the scale of $\mu$.

The ideal fields are now $\omega_x e_z+\gamma_j e_z+\mu f_j$ on $I_j$ and
$\omega_x e_z$ elsewhere. To remove the scalar in the same metric, we write
\[
 \mathcal T(\mathcal H_U+[(2+d)m-E_0-\beta_0]I)\mathcal T
             =F+UD-E_0 I+V+\mathcal R .
\]
Then $\mathcal R=\mathcal R_0+\mathcal T(V_c-\beta_0 I)\mathcal T$, so
\begin{equation}\label{eq:remainder}
 \|\mathcal T^2-I\|\le W^2\alpha,\qquad
 \pm\mathcal R\le W^{10}\alpha G,\qquad
 \|J^*\mathcal R J\|\le W^{20}\alpha^2/k^2 .
\end{equation}
The change of $V_c-\beta_0 I$ under congruence has norm at most
$3W^2\alpha(\|V_c\|+|\beta_0|)$. Its untransformed compression cancels
$L_b$ exactly, so Lemma~\ref{lem:linear} gives the last bound. In units
of exchange,~\eqref{eq:exchange} gives
\[
 \|J^*\mathcal R J\|/\mu\le W^{4160}k\alpha^2=W^{-240}.
\]
We compute the probabilities in
polynomial time in Section~\ref{sec:rational}.

\subsection{Matching the lower and upper energies}\label{sec:variational}

The corrected error is quadratic on the code but only linear on the
whole space. The separation estimate absorbs the mixed terms in the
lower bound; the trial state controls them in the upper bound.
For $M'=F+UD-E_0 I+V+\mathcal R$ we prove
\begin{equation}\label{eq:match}
                 |E(M')-E(M_{\rm sp})|\le W^{-3}\mu .
\end{equation}
\step{Lower bound} For a unit vector $Jz+y$ with $J^*y=0$ we reserve
$\rho UD$ for~\eqref{eq:separate}. The coupling
through~\eqref{eq:outgoing} obeys
\[
 (1-\rho)U\langle y,Dy\rangle+2\operatorname{Re}\langle y,A_{\rm col}z\rangle
 \ge -\|A_{\rm col}z\|^2/((1-\rho)U).
\]
This is completion of the square on the eigenvalue-one space of $D$. The difference from using $U$
in the denominator is at most $16m\rho\mu$ because~\eqref{eq:double} implies
\[
 \frac{\|A_{\rm col}\|}{\sqrt{U\mu}}\le
  2\sqrt{m-1}+W^{24}p/\sqrt U\le\sqrt{8m},\qquad
 \rho/(1-\rho)\le2\rho .
\]
This leaves~\eqref{eq:separate} available on $y$. On $Jz$ the remaining direct errors cost at most
$W^{30}p\mu+W^{20}\alpha^2/k^2$ by~\eqref{eq:logical} and~\eqref{eq:remainder}.

On $y$, $V$ and $\mathcal R$ consume at most
$(W^2\mu k^2+W^{10}\alpha)\langle y,Gy\rangle$.
Their mixed terms have absolute value at most
\[
 2\left(kW^2\mu+2W^{10}\alpha/k\right)\sqrt{\langle y,Gy\rangle},
\]
since $\langle Jz,GJz\rangle\le2/k^2$ and
$\|G^{-1/2}\mathcal R G^{-1/2}\|\le W^{10}\alpha$.

By~\eqref{eq:exchange}, $W^2\mu k^2+W^{10}\alpha\le W^{-50}/4$
and $kW^2\mu+2W^{10}\alpha/k\le3W^{10}\alpha/k$.
Writing $s_y=\sqrt{\langle y,Gy\rangle}$ and
$a=kW^2\mu+2W^{10}\alpha/k$, we have
\[
 2a s_y\le W^{-50}s_y^2/4+4W^{50}a^2,\qquad
 4W^{50}a^2\le36W^{70}\alpha^2/k^2\le W^{75}\alpha^2/k^2 .
\]
The remaining half of the separation bound is at
least $W^{-50}\|y\|^2/(2k^2)\ge W^3\mu\|y\|^2$. This restores the missing
norm when replacing $\langle z,M_{\rm sp}z\rangle$ by $E(M_{\rm sp})$.
With $\chi=\sqrt k\,\alpha=W^{-2200}$, dividing the errors by
$\mu\ge W^{-4140}/k^3$ gives at most
\[
 W^{30}p+16W^{-7}+(W^{4160}+W^{4215})\chi^2<W^{-3}.
\]

\step{Upper bound} Let $z$ be a unit minimizing spin vector and let $y$
be as in~\eqref{eq:trial}. Only the one-double component couples to
$A_{\rm col}z$. Since $Dy=-A_0z/U$, the collision contribution is exactly
\[
 U\langle y,Dy\rangle+2\operatorname{Re}\langle y,A_{\rm col}z\rangle
 =-U^{-1}\|A_{\rm col}z\|^2+U^{-1}\|(A_{\rm col}-A_0)z\|^2 .
\]
The last cost is at most $W^{49}p^2\mu$. By~\eqref{eq:trial} the free energy on $y$ costs at most
$W^{16}\mu/\sqrt k$, discarding $-E_0\|y\|^2$. The cost of terms of $V$ involving $y$ is at most
$W^2\mu(2\|y\|+\|y\|^2)$. The total $\mathcal R$ contribution is bounded by
\[
 W^{20}\alpha^2/k^2+W^{28}\alpha\mu+4W^{19}\alpha\sqrt\mu/k
\]
by~\eqref{eq:trial} and~\eqref{eq:remainder}. The mixed term divided by
$\mu$ is at most $4W^{19+2070}\sqrt k\,\alpha=4W^{-111}$.
The squared norm is $1+\|y\|^2$, so normalization costs at most
$W^3\mu\|y\|^2$ in the comparison with $E(M_{\rm sp})$.
Equations~\eqref{eq:exchange} and~\eqref{eq:trial} give
$\|y\|^2\le W^{20}/k^{5/2}$, hence $\|y\|\le W^{10}/k$.
Dividing all costs including~\eqref{eq:logical}
by $\mu$ gives at most
\[
 \begin{aligned}
 &W^{30}p+W^{49}p^2+W^{16}/\sqrt k+W^{4160}\chi^2+4W^{2089}\chi\\
 &\qquad +W^{28}\alpha+3W^{12}/k+W^{23}/k^2 < W^{-3}.
 \end{aligned}
\]
This proves~\eqref{eq:match}.

Because $\mathcal T$ is invertible, the physical energy after the scalar
shift is the minimum of $\langle v,M'v\rangle/\langle v,\mathcal T^2v\rangle$.
For unit $v$ the denominator lies in $[1-W^2\alpha,1+W^2\alpha]$ by~\eqref{eq:remainder}.
Bounding the numerator below by $E(M')$ and testing its minimizer place
the quotient minimum between $E(M')/(1\pm W^2\alpha)$, in reverse order
when the sign changes. The difference from $E(M')$ is at most
$2W^2\alpha|E(M')|$. Since $|E(M')|\le(W^3+W^{-3})\mu$, restoring the
scalar $(m-1)\mu$ from $M_{\rm sp}$ gives
\begin{equation}\label{eq:physical}
 |E_m(\mathcal H_U)+(2+d)m-E_0-\beta_0+(m-1)\mu-\mu E(H_{\rm spin})|
                           \le 2W^{-3}\mu .
\end{equation}
This proves the necessary comparison without an asymptotic remainder.

\subsection{Computing the calibration and rounding the output}\label{sec:rational}

We need the ordered probabilities in Section~\ref{sec:calibration} much
more accurately than localization alone provides. They can be recovered
without enumerating spin strings or position sets. For the coordinate
projection $D_x$ onto sites $1,\ldots,x$ and $n_x=\#\{j:X_j\le x\}$,
Cauchy--Binet gives
\begin{equation}\label{eq:count}
 \mathbb E[t^{n_x}]
 =\det(I_m+(t-1)\Phi^*D_x\Phi)
 =\det(I_N+(t-1)D_x\Pi).
\end{equation}
Indeed, each selected row in the prefix contributes a factor $t$ to the
minor expansion. The second equality uses $\det(I+AB)=\det(I+BA)$.
The sum of coefficients of degrees at least $j$ is $\Pr[X_j\le x]$.
First differences give the point probabilities and hence $P,\beta_j$.
Only the occupied projector is needed, so degeneracies within its range
cause no numerical ambiguity.

The arm ratios and weights, $\lambda,S,d,\kappa$ and $h$ are rational with polynomial
bit length. The products have polynomially many factors, and a common
denominator for each sum can be formed by multiplying denominators.
By~\eqref{eq:conductances} and~\eqref{eq:orbitals}, $8L^2h$ has spectrum in $[0,1/2]$ on $\ran\Pi$
and in $[2,\infty)$ on its complement. For any positive integer $b$ the
rational filter
\[
 \Pi_b=(I+(8L^2 h)^b)^{-1},\qquad \|\Pi_b-\Pi\|\le2^{-b}
\]
therefore suffices. We can obtain $E_0$ as $\tr(h\Pi)$ and $\beta_0$
as $\tr(\Pi Q_0)$. Neither trace requires resolving individual occupied
eigenvalues.

The determinant can amplify a small error in the occupied projector.
On $|t|=1$ all columns
of the matrices in the last determinant of~\eqref{eq:count}, with either
projector or filter, have norm at most three. Replacing columns one at a
time and using Hadamard's bound gives error at most
$e_b=2N3^{N-1}2^{-b}$ on the circle, hence also on each coefficient. The
coefficients for $\Pi_b$ can be computed exactly by interpolation at
$0,\ldots,N$. Clearing denominators before powering, taking minors and
solving the rational systems uses polynomial bit length in $N,b$ and
the input length. In particular the powers require only $b$ times a
polynomial bound on the bit length of $8L^2h$ and $\log N$.

The filtered polynomial can have degree $N$, not just $m$. We sum through
degree $N$ in every prefix tail. Two such tails give a point mass with
error at most $2(N+1)e_b$. Since the intervals are disjoint,
$\|\Delta P\|_\infty\le D_b=2N(N+1)e_b$. For $j\ge1$ the error in
$\beta_j$ is at most $D_b\max_x|q_x|+(1+D_b)\max_x|\Delta q_x|$,
using the absolute mass of the approximate distribution. For a fixed
matrix $B$ equal to $h$ or $Q_0$ the trace error is at most $N\|B\|2^{-b}$;
approximating $Q_0$ adds at most $N\|\Delta Q_0\|$ since $\|\Pi_b\|\le1$.

If $\|\Delta P\|_\infty\le1/4$, the Neumann series gives
$\|(P+\Delta P)^{-1}\|_\infty\le4$; the inverse identity then bounds its
change by $8\|\Delta P\|_\infty$. All other operations
after~\eqref{eq:count} are polynomially many sums and products of bounded
degree, including formation of $Q_0,q_x$ from approximations to the
square roots. Thus $O(N+\log(1/\delta))$ bits with a sufficiently
large fixed constant suffice for total absolute error $\delta$ in the
calibration. This is the approximation precision, not a bound on the
length of intermediate exact integers. One may double precision until the preceding bounds and
rational interval bounds on the scalar operations certify the desired
accuracy. The fixed positive $U$ is approximated separately with
$u\ge U^{-1}$ available.

The lower bound $q_*=W^{-4200}/k^3\le\mu$ lets us set the rounding
precision in advance. We compute a rational $\mu_*>0$ within
$\varepsilon q_* /(100W^3)$ of $\mu$, and a rational $c$ within
$\varepsilon q_* /100$ of $(2+d)m-E_0-\beta_0+(m-1)\mu$. We round the
fields to rationals within total component error $\varepsilon q_* /100$ of their ideal
values. The field error bounds the operator error because the on-site
Pauli terms vanish on holes and doubles and have norm one on single
occupations. Since $|E(H_{\rm spin})|\le W^3$ and $\mu_*\ge\mu/2$,
the total error in~\eqref{eq:simulation} is at most
$2W^{-3}\mu+3\varepsilon q_*/100<\varepsilon\mu_*$ by~\eqref{eq:physical}
and $\varepsilon\ge W^{-1}$. Finally,
\[
 \max_x\|b_x\|_2\le
 \frac{200}{k\ell}+\frac{2W^6\alpha}{k^2}+B\mu+\varepsilon q_* /100
 \le \frac{202W^{2200}}{k^{3/2}}\le N^{-3/2+\eta}
\]
by $N\le W^2 k$ and $k^\eta\ge W^{9000}$. This proves
Lemma~\ref{lem:hub}.\hfill$\square$

\subsection{A field-free extension of the path}\label{sec:tail}

We must choose the physical length after fixing the wells to control
both the gap and the number of programmed sites in Theorem~\ref{thm:hub}.
The extra sites remain connected by unit hopping. Restricting the
electrons to the original interval would give only an upper bound.

\begin{lemma}[Extension by a field-free interval]\label{lem:tail}
Keep the parameters of Lemma~\ref{lem:hub}, writing $n=2L(m+1)-1$
for the original length. For every $N\ge n$ we can achieve
\eqref{eq:simulation} on $N$ sites with the same bounds on $\mu,\mu_*$
and with
\[
 b_x=0\quad(x>n),\qquad
 \max_x\|b_x\|_2\le 202 W^{2200} k^{-3/2}.
\]
The fields and shift may be recalculated for this length. The cost is
polynomial in the previous parameters and $N$.
\end{lemma}

\begin{proof}
For $N=n$ the preceding construction suffices. For $N>n$ let
$v_x=d=32/k^2$ for $x>n$ and use
$h=\mathcal D+\operatorname{diag}(v_x)$ on the full interval. In the
original sum of positive forms retain the last directed edge, now with a
variable value at $n+1$. To it add
\[
 \sum_{x=n+1}^{N}|z_{x+1}-z_x|^2+
 d\sum_{x>n}|z_x|^2-(r_L^{-1}-1)|z_{n+1}|^2,\qquad z_{N+1}=0 .
\]
The diagonal at $n+1$ is $r_L^{-1}+1+d-(r_L^{-1}-1)=2+d$ and the
interface entry is $-1$, even when $N=n+1$ and the next edge ends at
the Dirichlet boundary. Since $r_L^{-1}-1\le6/k^3$, the added form
dominates $(d/2)\sum_{x>n}|z_x|^2$. In particular the global lower bound
$v_x\ge-8/k^2$ still holds. The smoothness estimate for $v$ will be
used only on the original interval.

\step{Response of the outer arm}
At fixed center values, minimizing the new form changes only the right
outer coefficient in~\eqref{eq:wells}, from $\tau_o$ to some
$0\le\tau_+\le\tau_o$, by comparison with zero extension. On the original
part of that arm the new multiplier is $w_i(1-\tau_+ R_i)$. Indeed the
scaled increments have constant current, whose value at unit boundary
data is the minimized energy by stationarity. Thus the original entry
bounds for $A/\sqrt g-U_0$ apply on $1,\ldots,n$. Beyond $n$ only its last
column can be nonzero and the additional norm is at most
$\sqrt{2\tau_o/(dg)}\le W^2p^2$. The original Frobenius estimate on
the first $n$ rows is at most $64W^{5/2}p$, leaving room in
\eqref{eq:approx}. For the second estimate there, telescope from centers
on the original arms and use the added form for the remaining sites.
Each part of the squared norm is controlled by $4L^2$ times its own
part of the energy, since $2/d\le4L^2$. Equations~\eqref{eq:orbitals} and~\eqref{eq:rotate}
follow unchanged, with the same model orbitals extended by zero.

\step{Summing the collision error}
The current identity~\eqref{eq:flux} is independent of the length. We
cannot simply sum its uniform error over an arbitrarily long interval.
In an eigenbasis of the occupied space each column $f$ on the extra sites
satisfies
\[
 f_{x-1}+f_{x+1}=(2+d-E)f_x,\qquad E\le 12\lambda,\quad f_{N+1}=0 .
\]
For $q=1-1/k$ we have $q+q^{-1}=2+1/[k(k-1)]\le2+d-12\lambda$.
Thus backward induction from
$N+1$ gives $|f_x|\le q|f_{x-1}|$ for $x>n$. Indeed
$|f_{x+1}|\le q|f_x|$ implies
$|f_{x-1}|\ge(2+d-E-q)|f_x|\ge q^{-1}|f_x|$. The added form bounds
the summed tail mass by $2E_0/d$. Shifting the sum by $i-n$ sites and
using invariance of row norms under a change of orbital basis gives
\[
 \sum_{x>i}\|\phi_x\|^2\le q^{2(i-n)}\,2E_0/d
          \qquad (n\le i\le N).
\]
At the right endpoint the current is zero. Summing from that end gives
a bound on the true current at cuts where the model current vanishes, namely
$12\lambda\sum_{x>i}\|\phi_x\|^2$.

Summing the squares of these bounds over cuts gives at most
$(12\lambda)^2(2E_0/d)^2/(1-q^4)\le W^{10}\lambda^2p^4 k$,
since $(1-q^4)^{-1}\le k$.

For doubles at $x\le n$ the previous calculation involves only $n\le W^2k$
possible double sites. At $x>n$ both incident cuts
are covered by the new estimate. Complementation, spin contraction
and the factor $\sqrt2$ give additional error at most
$2\sqrt2 W^5\lambda p^2\sqrt k\le W^7 p^2\sqrt\mu$.
Adding this to $8W^{3/2}(W^{18}+W^{12})p\sqrt\mu$ from
Section~\ref{sec:collision}
retains~\eqref{eq:double}. The spectator and trial orbitals are unchanged.
The trace and separation estimates use the global lower bound on $v_x$
and the same orbital gap.

\step{Terminating the magnetic field}
For the slopes of Section~\ref{sec:stagger} take
$t'_x=t_{(x-n+\ell/4)\bmod\ell}$. Then $t'_n=0$, so the periodic
primitive with $r_n=0$ also has $r_{n+1}=0$. These
choices preserve $|r_x|\le\ell$ and the period averages. We define $a_x$
as before through $n$ and zero beyond. Then $a_n=a_{n+1}=0$, so
$\omega_x=0$ for $x>n$ and the edge across the interface has unchanged
weight. In the summation by parts through $n$ the boundary product is
zero even for a nonzero spinor at $n+1$. The oscillating sum covers
edges $0,\ldots,n$. Since $\ell\mid k\mid(n+1)$, the partial sums
$S_i=\sum_{x=0}^i((t'_x)^2-\kappa)$ satisfy $S_n=0$. Partial summation
therefore uses differences only through $i=n-1$ on the original
interval, with $b(x)$ extended constantly at its ends for this estimate.
The scalar comparison on the extra sites is exact. This proves
\eqref{eq:scalar} on the whole path.

We recompute $\Pi,E_0,\beta_j$ and the longitudinal correction on this
path. The proof of~\eqref{eq:remainder} uses the same bounds, as do the
two variational inequalities. For the trial energy the upper bound on
$v_x$ is needed only on the original supports. The filter still separates
the occupied space and~\eqref{eq:count} now uses the full length $N$.
Only the fields on the first $n$ sites are rounded, leaving the tail
exactly field-free.
\end{proof}

\section{Decision problems and QMA membership}\label{sec:electron}

The length of the field-free interval determines how the exchange and
field strengths compare with powers of the physical length. At half
filling there is no such freedom, and we instead increase the repulsion.

\subsection{Thresholds at fixed repulsion}\label{sec:fixed}

We start from the $s=1$ family recovered in Section~\ref{sec:decision}, with
$B=5$, thresholds $\alpha<\beta$ and $\varepsilon=\min(1,\beta-\alpha)/8$.
Fix $\nu,\delta,\xi,\omega$ as in Theorem~\ref{thm:hub}. With $k$ of order
$N^t$ up to powers of $W$, the field, support and decision gap call for
$3t/2>\nu$, $t<\omega$ and $3t<\xi$, respectively. We choose a rational
$t$ and then the scale parameter $\eta$ for Lemmas~\ref{lem:hub}
and~\ref{lem:tail} by
\[
 \frac{2\nu}{3}<t<\min(1,\omega,\xi/3),\qquad
 \eta=\min\{3/2-\nu/t,\ \xi/t-3,\ \omega/t-1,\ \delta\}.
\]
The interval is nonempty even at $\nu=0$, and $0<\eta\le3/2$. The choice makes $k$ large
enough to absorb every fixed power of $W$ needed below.

We can now choose the length
$N=\max(n,\lceil k^{1/t}\rceil)$, using integer powers and root
comparisons. Then
\[
 k^{1/t}\le N\le W^2 k^{1/t},\qquad k^\eta\ge W^{9000}.
\]
Indeed $N^\delta\ge k^{\delta/t}\ge k^\eta$ and
$N^\omega\ge k^{\omega/t}\ge k^{1+\eta}$. Hence $m\le W\le N^\delta$
and $n\le W^2 k\le N^\omega$. Along the hard family $m$ grows and
$N\ge n>2Lm$, so $m/N<1/(2L)\to0$.

The upper bound on $N$ and
Lemma~\ref{lem:tail} give
\[
 N^\nu\max_x\|b_x\|_2
 \le 202W^{2203} k^{\nu/t-3/2}\le1 .
\]
In contrast, the decision gap uses the lower bound on $N$. By~\eqref{eq:simulation}
the new thresholds are
\[
 a=\mu_*(\alpha+\varepsilon)-c,\qquad b=\mu_*(\beta-\varepsilon)-c .
\]
The spin gap satisfies $\beta-\alpha\ge8\varepsilon\ge8/W$, and
$\mu_*\ge\mu/2$ by rounding. Thus~\eqref{eq:exchange} gives
\[
 b-a\ge\tfrac34\mu_*(\beta-\alpha)
       \ge 3W^{-4141} k^{-3}\ge k^{-\xi/t}\ge N^{-\xi}.
\]
All exponents are independent of the input, and the spin gap is inverse
polynomial in $m$. The construction therefore runs in polynomial time.
This proves hardness in Theorem~\ref{thm:hub}.

\subsection{Half filling with growing repulsion}\label{sec:half}

At one electron per site a hop out of the singly occupied space creates
a hole and a double. When the repulsion grows, ordinary second-order
perturbation theory controls this process.

\begin{corollary}\label{cor:half}
For each fixed $a>0$ there exists a fixed integer $C$ such that the half-filled
problem with $m=N$, hopping one, $U=N^C$ and $\max_x\|b_x\|_2\le N^{-a}$
is QMA-complete.
\end{corollary}

\begin{proof}[Proof of hardness]
We apply the large-repulsion superexchange argument of~\cite{SV} to
the spin path of~\cite{PW}. The hard antiferromagnet has field bound five
and gap at least $N^{-b}$, where the fixed integer $b\ge1$ absorbs the constants.
Let $V$ be the hopping with its minus sign and $W_f$ the magnetic term with the
spin fields. On the half-filled sector take $t=U^{-1}$. With the fields divided
by $U$ the physical Hamiltonian is $U(D+tV+t^2 W_f)$.

The kernel of $D$ consists of states with one electron per site. One hop produces
a hole and a double at cost one in $D$. Only a hop back along the same bond can
return to the kernel. Each of the two double sites receives $-\sqrt{2}$ times
the singlet contraction, as in~\eqref{eq:outgoing}. Their contributions sum to
$4P_e=I-\sigma_e\cdot\sigma_{e+1}$ in the hopping square. Thus~\eqref{eq:schur}
gives $S_2=H_{\rm spin}-(N-1)I$. Each hopping channel on a bond has norm
one, so $\|V\|\le2(N-1)$ and $\|W_f\|\le5N$. By~\eqref{eq:expansion}
with $B=10N$,
\[
 |U E_N(\mathcal H_U)-E(H_{\rm spin})+N-1|\le 8(80N)^3/U .
\]
Taking $C=b+\lceil a\rceil+36$ ensures $t\le 1/(160N)$, error less than
$N^{-b}/8$ and $5/U\le N^{-a}$ for $N\ge2$. We subtract $N-1$ from both spin
thresholds, move them inwards by $N^{-b}/8$ and divide both by $U$.
The gap remains inverse polynomial.
\end{proof}

\subsection{Membership}\label{sec:membership}

For electrons the verifier must also select the prescribed charge. In the
ordering of the $2N$ modes by site and then spin, fermionic hopping
across modes $i<j$ contributes the parity of the intervening occupations. The sum of
the two hopping directions before the overall minus sign is
\[
 \frac{X_iX_j+Y_iY_j}{2}\prod_{i<r<j} Z_r .
\]
There is just one intervening mode. The on-site spin terms act as Pauli matrices on
single occupations and vanish on a hole or a double. To select charge $m$, let
$\widehat n$ be the total occupation and add $Q(\widehat n-mI)^2$ with an integer
$Q>2M_0+1$, where $M_0$ bounds the unpenalized full-space norm. The Hamiltonian
conserves charge. Every wrong sector has energy at least $Q-M_0>M_0+1$, and the
penalty adds only polynomially many Pauli coefficients of polynomial size. This
penalty is used only by the verifier.

In either model we approximate the coefficients by rationals with total
absolute Pauli coefficient error at most $\min(1,(b-a)/8)$. Moving the
thresholds inwards by this allowance leaves at least three quarters of
the original gap. Denote the adjusted thresholds by $a',b'$ and the
rounded operator by $H=\sum_i a_i P_i$ with Pauli products $P_i$, including
the identity. If $M=\sum_i|a_i|$ vanishes the energy is zero. Otherwise
$a'<-M$ forces \no{} and $b'>M$ forces \yes{} on promised inputs.

For the remaining thresholds the verifier measures $P_i$ with probability
$|a_i|/M$ and accepts on outcome $-\operatorname{sign}(a_i)$, with a
deterministic outcome for the identity. The acceptance operator is
$(I-H/M)/2$, giving a gap $g=(b'-a')/(2M)$. A dyadic sampling distribution
with total absolute error below $g/8$ leaves a margin of at least $3g/8$
on either side of the original acceptance midpoint. The verifier compares
the empirical mean on polynomially many registers to that midpoint.
A product of optimal witnesses gives completeness. The repeated test is
diagonal in a product eigenbasis of the actual, rounded single-register
acceptance operators. On each product
eigenvector the outcomes are independent and their probabilities are at most the
optimal single-register probability. The Chernoff bound gives soundness on all
these eigenvectors and hence also on entangled witnesses. Polynomial time caps may
be imposed off the promise. This completes the proofs of Theorems~\ref{thm:xxz}
and~\ref{thm:hub} and Corollary~\ref{cor:half}.

\subsection{Fixed real couplings}\label{sec:effective}

The energy estimates hold for every real $s$. But suppose $s<-1$ is
noncomputable and the field cap admits zero. The two bond sectors have
minima $s$ and $-s-2>s$; all spins up attain the first simultaneously,
so $E=(N-1)s$. A uniform QMA verifier over a computable gate set would
make $s$ computable. Exhaustive finite matrix calculations approximate
its maximum acceptance to error less than $1/12$, enough to classify
promised inputs at $1/2$ for completeness $2/3$ and soundness $1/3$.

On a hardwired integer interval containing $s$, consider a grid of spacing
$1/(N-1)$. Each adjacent pair, multiplied by $N-1$, gives thresholds
separated by one. A \yes{} answer excludes values of $s$ at or above the
upper grid point and a \no{} answer excludes those at or below the lower
one. Only the cell containing $s$ can be unpromised, and either answer
there is harmless. Using the original endpoints as outer bounds brackets
$s$ to width at most $2/(N-1)$ for arbitrarily large $N$, a contradiction.

\clearpage
\section{Scope and finite checks}\label{sec:checks}

The reductions leave open the limiting exponents $\nu=3/2$ for electrons
and $\eta=0$ for XXZ. They give no constant promise gap in total energy.
The charge restriction $m\le N^\delta$ allows growth with $N$.
For constant $m$ even the full charge sector has polynomial dimension
$\binom{2N}{m}$. At $U=0$ one need only fill the lowest one-particle modes.
The inequalities $\xi>2\nu$ and $\omega>2\nu/3$ describe
the construction. We do not prove converse bounds. The estimates do not cover fixed
repulsion at half filling, unrestricted charge, or vanishing absolute
fields at general XXZ anisotropy. They give no conclusion for the
one-component Bose--Hubbard chain. The polynomial overheads have large
exponents.

The companion program \texttt{verify.py} tests finite instances of the
identities used in the proof. Its calculations use exact arithmetic.

\step{Spin chains}
The tests cover the two-spin spectrum and centered Gram matrix, the
oriented volume, planar frames, mediators, the dimer response and
fourth-order interactions including a shared terminal. They also check
the moment and interpolation nodes. Short paths test the minimizing
extension and adjacent minors. The sector and center-flip checks use
paths of lengths $13$ and $17$ and unnormalized exterior columns; the
flip calculation uses the disjoint model orbitals. Grouped sums test
fields, scalars and thresholds at $N=139297$ for both profiles.

\step{Electrons}
Invariant orbital spaces for $m=2,3,4$ test the cut identity and outgoing
collision map without requiring a lowest-band assumption. Other tests
cover the ideal contact Gram matrix, half-filled hopping square, smooth
wells, Sturm counts and the spatial part of the trial extension. The magnetic tests check a
single row and boundary edges, the tensor congruence, the periodic
slope identity, ordered probabilities and the longitudinal correction.
The rational filter is tested on a separate diagonal spectrum.
The field-free tests check the interface, the outer response and the
backward decay inequality at selected energies. Power comparisons check selected
error budgets.

The separation estimate~\eqref{eq:separate}, the two variational bounds at
fixed $U$ and the complexity and soundness arguments are proved in the text.
The examples do not implement the reduction at its sufficient scales.

\section*{Author contributions and use of AI}
Peiwei Wu and Qian Peng conceived the research program, shaped the theoretical framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI tools (Antigravity and Codex) assisted with proof exploration, verification scripting, and manuscript preparation.

\end{document}